\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=26mm,bottom=28mm,footskip=14mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm,booktabs,xcolor,microtype}
\usepackage{hyperref}
\definecolor{blue}{HTML}{174C68}
\hypersetup{colorlinks,linkcolor=blue,citecolor=blue,urlcolor=blue,
 pdftitle={Bilinear dispersion for three prime divisors of neighbouring linear forms},
 pdfauthor={Brice Pouly},pdfsubject={Analytic number theory},bookmarksopen=true,bookmarksopenlevel=1}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\A}{\mathcal A}
\newcommand{\D}{\mathcal D}
\newcommand{\Ltbl}{\mathcal L}
\newcommand{\obs}{\mathcal O}
\newcommand{\R}{\mathcal R}
\newcommand{\PP}{\mathcal P}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\q}{\boldsymbol q}
\newcommand{\e}{\mathrm e}
\newcommand{\eph}[2]{\e_{#1}\!\left(#2\right)}
\newcommand{\oo}{o(1)}
\newcommand{\xo}{X^{\oo}}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\inv}[1]{\overline{#1}}
\newcommand{\ph}{\varphi}
\newcommand{\eps}{\varepsilon}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}}
\newcommand{\vf}{\widehat f}
\newcommand{\Pmin}{P^{-}}
\newcommand{\Pmax}{P^{+}}

\allowdisplaybreaks[2]
\title{\vspace{-14mm}\Large\bfseries Bilinear dispersion for three prime divisors\\[2pt] of neighbouring linear forms}
\author{Brice Pouly\thanks{Prepared with AI assistance. The scope of this assistance is described at the end of the paper.}}
\date{\vspace{-4ex}}
\hypersetup{pdfinfo={DOI={10.5281/zenodo.25165499}}}
\begin{document}
\maketitle
\begin{abstract}
Let $mn\asymp X$. We prescribe prime divisors $q_1,q_2,q_3$ of $mn+1,3mn+1,3mn+2$, respectively, with $X^{0.167}<q_i\le X^{0.168}$. For $n\asymp X^\xi$ with $0.336<\xi<2.372/7$, we prove a power saving for the bilinear discrepancy with two arbitrary bounded sequences and an arbitrary joint weight on the triples. The three interval cutoffs may vary with the triple.
Suppose neither sequence sees $q_3$. With main term $1/(q_1q_2q_3)$, disjoint access to the first two primes is necessary and sufficient for a uniform power saving. Centring at each prime allows both sequences to use the entire pair. At $\xi=253/750$ the relative bound $X^{-1/1500+o(1)}$ is optimal in both enlarged classes.
We apply the estimate to a divisor condition on the cofactor $t$ in $pt\asymp X$. Given the exact triple and the valuations of the three forms at primes up to $\exp((\log X)^\alpha)$, $0<\alpha<1$, the absolute conditional bias of the Liouville sign of $t$ is $O((\log X)^{\alpha-1})$ on average over the observations in the selected population. For $X^{0.498}<p\le X^{0.502}$ we give a selection depending on the triple that covers at least $28.89\%$ of incidences in the limit inferior. We prove separately that the increase over a specified fixed interval is at least $0.7847$ percentage points in the limit inferior.
\end{abstract}
\begingroup\small\tableofcontents\endgroup
\clearpage

\section{What may the two sequences know?}\label{sec:intro}

Suppose that $q_1\mid mn+1$. A nonprincipal character $\chi$ modulo $q_1$ then gives
\[
  \overline{\chi(-1)}\,\chi(m)\chi(n)=1.
\]
The two character sequences have small means on long intervals. Their normalized product is constant on the entire congruence. If we prescribe two more prime divisors, can we recover cancellation while allowing the two sequences to retain this knowledge of $q_1$?

Consider the forms
\[
 F_1(x)=x+1,\qquad F_2(x)=3x+1,\qquad F_3(x)=3x+2.
\]
Our triples $\q=(q_1,q_2,q_3)$ are ordered and consist of distinct primes in
\[
                  X^{0.167}<q_i\le X^{0.168}.
\]
Write $Q=q_1q_2q_3$ and $I_i(x)=\ind_{q_i\mid F_i(x)}$. The choice of main term matters. We consider
\begin{equation}\label{eq:kernels}
 I_{\q}=\prod_i I_i,\qquad
 A_{\q}= I_{\q}-1/Q,\qquad
 G_{\q}=\prod_{i=1}^3\Gamma_i,\qquad
 \Gamma_i(x)=I_i(x)-\frac{\ind_{q_i\nmid x}}{q_i-1}.
\end{equation}
The first discrepancy compares the full incidence with its density on all integers. The second keeps just the characters nonprincipal at every one of the three primes. Indeed if $a_i$ denotes the unit root at site $i$, orthogonality on the units gives
\[
  \Gamma_i(x)=\frac{1}{q_i-1}
       \sum_{\substack{\chi\bmod q_i\\\chi\ne\chi_{\rm pr}}}
                  \overline{\chi(a_i)}\chi(x).
\]
Here $\chi_{\rm pr}$ is the principal character and all characters are zero off the units. The product of these expansions omits the character supported on just the first site in our opening example.

\subsection{Two estimates and an obstruction}

Let $MN\asymp X$, $N=X^\xi$. All limits are as $X\to\infty$ and all constants implicit in the comparison of lengths are fixed. Let $\D$ range over domains given by intervals on $m,n$ and $mn$, inside $M<m\le 2M$, $N<n\le 2N$. A cutoff may be vacuous. For $V=A$ or $G$ put
\[
 \mathcal S_V(\alpha,\beta)=
 \sum_{\q}\ \max_{\D}
 \abs{\sum_{(m,n)\in\D}\alpha_{\q,m}\beta_{\q,n}\,V_{\q}(mn)}.
\]
All sequences are complex and $1$-bounded. They are fixed before the maxima. Equivalently, one can use arbitrary domains $\D_{\q}$ and put the absolute value outside the triple sum with an arbitrary joint weight $|b_{\q}|\le1$. Indeed the phases can align the sums. The weights and domains are chosen for each triple before evaluating the summand at $m,n$.

Throughout this section, $\xi$ ranges over a compact subinterval of
\begin{equation}\label{eq:range}
 0.336<\xi<2.372/7,\qquad
 \eta(\xi)=\frac12\min\left\{\xi-0.336,\ 
       \frac{\xi-0.252}{8}-(\xi-0.328)\right\}.
\end{equation}
All $o(1)$ in powers of $X$ are uniform on such compact sets.

\begin{theorem}[Fixed sequences]\label{th:fixed}
For $\alpha_{\q,m}=\alpha_m$ and $\beta_{\q,n}=\beta_n$ one has
\begin{equation}\label{eq:fixed}
             \mathcal S_A(\alpha,\beta)+\mathcal S_G(\alpha,\beta)
               \ll X^{1-\eta(\xi)+\oo}.
\end{equation}
No distribution or support assumption on either sequence is needed.
\end{theorem}

Here $X^{0.501}<Q\le X^{0.504}$. The largest saving in \eqref{eq:range} is $1/1500$, at $\xi=253/750$. For comparison, the following uniform exponents are the smaller endpoint values of the same concave function.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
$\xi$ range & $[0.3361,0.3388]$ & $[0.3365,0.338]$ & $[0.337,0.3375]$\\
$\min\eta$ & $0.000025$ & $0.00025$ & $0.0005$\\
\bottomrule
\end{tabular}
\end{center}

\begin{theorem}[Dependence on the primes]\label{th:data}
Fix two sets $E,H\subseteq\{1,2\}$. Allow $\alpha$ to depend on $(q_i)_{i\in E}$ and $\beta$ on $(q_i)_{i\in H}$, in addition to their respective integer arguments. Neither sequence depends on $q_3$.
\begin{enumerate}
\item For $A$, the estimate $\mathcal S_A\ll X^{1-\eta(\xi)+\oo}$ holds if $E\cap H=\varnothing$. If $E\cap H\ne\varnothing$ there are sequences for which $\mathcal S_A\gg X$.
\item For $G$, the estimate $\mathcal S_G\ll X^{1-\eta(\xi)+\oo}$ holds even for $E=H=\{1,2\}$.
\end{enumerate}
In these equal size ranges one may permute the three roles together with the forms. For both kernels and $0.336<\xi\le253/750$, the exponent is optimal up to $o(1)$ already for $E=\{1,2\}$, $H=\varnothing$ and $\beta_n=1$.
\end{theorem}

For instance $\alpha_{q_1,m}\beta_{q_2,n}$ is allowed with either centring. To check the obstruction for $A$, take an index $i$ common to the two sets, the unit root $a_i$ of $F_i$ modulo $q_i$, and a nonprincipal character $\chi_i$ there. Use $\chi_i(m),\chi_i(n)$ and $b_{\q}=\overline{\chi_i(a_i)}$. The incidence part on the full rectangle is the unweighted count. For each $n$ coprime to $Q$ there are $M/Q+O(1)$ choices of $m$, and the other $n$ give none. Since $M/Q$ tends to infinity by a power and
\begin{equation}\label{eq:massq}
           \sum_{\q}1/Q\longrightarrow \big(\log(168/167)\big)^3
\end{equation}
by Mertens' theorem, the total is $\asymp X$. The subtracted part is $o(X)$ by periodicity in both variables. This argument also explains why the weight $b_{\q}$ cannot be allowed to read $mn$.

The lower bound for disjoint data in Theorem~\ref{th:data} is of a different nature. For each fixed pair of primes it uses independent signs on the third prime. The first sequence then takes the sign of a row sum. This last choice uses the pair. This leaves open the best exponent for fixed sequences in Theorem~\ref{th:fixed}, as well as sharpness on the decreasing branch $\xi>253/750$ in the enlarged classes.

\subsection{Comparison with earlier estimates}\label{sec:literature}

\paragraph{Which characters are removed?}
Let $a$ be the unit class modulo $Q$ given by the three roots $a_i$. Drappeau \cite[(5.1) and Theorem 5.1]{Dra} obtains cancellation for general sequences using the kernel
\[
 u_R(y;Q)=\frac{1}{\ph(Q)}
      \sum_{\substack{\chi\bmod Q\\\operatorname{cond}(\chi)>R}}\chi(y).
\]
Since $Q$ is squarefree the conductor is the product of the primes at which the component is nonprincipal. For all $x$, including nonunits,
\begin{align*}
 G_{\q}(x)&=u_R(x\bar a;Q)
       &&\big(\max_{i<j}q_iq_j\le R<Q\big),\\
 A_{\q}(x)&=u_1(x\bar a;Q)+\frac{\ind_{(x,Q)=1}}{\ph(Q)}-\frac1Q .
\end{align*}
The second identity retains a correction because $1/Q$ counts all integers. In the first identity $R$ removes every proper conductor.

Drappeau's binary estimate requires $N\le Q_{\rm block}^{2/3-\eps}$ for a dyadic scale $Q_{\rm block}$ of moduli. Here $\log_X Q_{\rm block}\le0.504+o(1)$, so that condition forces $\xi<0.336$ for fixed $\eps>0$ and large $X$. It also uses a common ratio of small integers and a small conductor cutoff. Pascadi \cite[Section 4, Theorem 4.1]{Pas} permits three bounded sequences in a triple convolution with a common ratio and cutoff $D\le x^\eps$. In Theorem~\ref{th:local} the two sequences may be chosen afresh at each fixed modulus, while the remaining prime carries an arbitrary unit class.

\paragraph{The order of the two squares.}
Polymath \cite[Section 5.5, before Proposition 5.12]{Poly} keeps one factor outside the second Cauchy--Schwarz inequality. This is the order we use. For iterated differencing see also \cite[Remark 4.15]{Poly} and Irving \cite[Lemma 2.2]{Irving}. Here the two prime periods left by the second square can be removed successively. We track the unit restrictions and average the exceptional common factors over shifts, prime differences and frequencies.

Theorem 5.1 of \cite{Poly} requires dense divisibility. By Definition 2.1 there, a modulus with no divisor strictly between $1$ and $X^{0.167}$ needs a density parameter at least $0.167$ in the exponent, up to endpoint losses. Indeed any smaller parameter would demand a divisor in this gap. Even the weakest necessary numerical condition $14\delta<1$ in that theorem then fails.

\paragraph{Direct groupings of the primes.}
A comparison of sizes alone would miss an important case. In Maynard's well-factorable estimate \cite[Proposition 8.2]{M2}, take scales $X^a,X^b,X^c$ for the three groups, with $a\le0.336$, $b\le0.168$, $c=0$ for the grouping into a pair, a single prime and a bounded factor. On $0.3361\le\xi\le0.3388$ the following are lower bounds for the slacks before the $\eps$ losses.
\begin{center}
\begin{tabular}{@{}lr@{\qquad}lr@{}}
\toprule
Condition&Slack&Condition&Slack\\ \midrule
$a<\xi$&$0.0001$&$2\xi+b+2c<1$&$0.1544$\\
$2\xi+a+4b+3c<2$&$0.3144$&$\xi+a+5b+2c<2$&$0.4852$\\
\bottomrule
\end{tabular}
\end{center}
Thus all four size tests pass. That proposition uses separate weights on the groups, a fixed residue, a roughness condition and Siegel--Walfisz on the short sequence, and the principal term on the units. Here the residues at the three sites are $-1,-\overline{3},-2\overline{3}$, respectively. They do not come from a common fixed integer. We allow a joint weight and the dependence in Theorem~\ref{th:data}, and obtain a power saving.

For the direct splits into two nonempty groups in \cite[Proposition 8.2]{M1} and \cite[Proposition 5.3]{M3}, the smallest possible exponent in the product with powers $7$ and $12$ is at least $7(0.334)+12(0.167)=4.342$, above the bound $4$. The first proposition takes absolute values for a fixed residue. The second allows compatible residue classes. In \cite[Proposition 5.1]{M3}, with $\Delta=\log_X Q-1/2>0$, the group bounded in exponent by $0.1-3\Delta$ cannot contain a prime from our band. With one prime per group, Proposition 5.2 there would require $\xi>0.334+1/4+13\Delta/2$.

For a split into two nonempty groups, condition (14) in Li \cite[Theorem 1.3]{Li} has left-hand exponent at least
$0.3361/2+0.334/2+4(0.167)=1.00305$ on $[0.3361,0.3388]$ even for the most favourable split. The unequal box of Section~\ref{sec:sizes} will pass Li's size tests. In both comparisons we address direct applications of the stated results.

\subsection{The route to a sign estimate}

We first prove a local inequality for one fixed squarefree modulus and one varying prime. Section~\ref{sec:two} gives the fixed-sequence proof, then handles the two distinct information constraints and the sharpness assertion. An unequal choice of prime sizes in Section~\ref{sec:sizes} permits a product as large as $X^{0.520}$.

For the application write $x=pt$, with $p$ prime. A divisor $k$ of $t$ in a suitable range provides $n=k$ and $m=pt/k$. If several $k$ qualify, counting the factorisations would change the distribution of $t$. Section~\ref{sec:app} defines the population and states the sign and counting results. The steps that follow have different roles. We remove the three congruences from the selected law, cancel the sign in the resulting reference law and compute the mass of the full incidence population, including the unselected part. An elementary family of divisors then gives a positive lower bound for the actual increase in coverage. The finer estimates of the total coverage use a finite calculation in Appendix~\ref{sec:finite}.

\section{Dispersion with one fixed modulus}\label{sec:local}

Fix a squarefree $r\asymp X^\rho$ and a unit $a\bmod r$, allowing $r=1$. Let $s$ run over the primes in $(S,2S]$ coprime to $r$, where $S=X^\sigma$. For each of them choose a unit $c_s\bmod s$. In this section the subscript of $I$ is a modulus, so that
\[
  I_r(x)=\ind_{x\equiv a\bmod r},\qquad I_s(x)=\ind_{x\equiv c_s\bmod s}.
\]
The sequences $\alpha_m,\beta_n$ and weights $b_s$ may all be chosen anew for this $r$. Only $b_s$ can read $s$. Put
\[
 \mathcal T_r=\sum_s b_s \sum_{(m,n)\in\D_s}
   \alpha_m\beta_n I_r(mn)\big(I_s(mn)-1/s\big).
\]
We use the same length and interval conventions as above. Write
\[
 z=\rho+\sigma,\quad h=(z+\sigma+\xi-1)_+,\quad
 w_j=z+(2-j)\sigma\quad(0\le j\le2),
\]
where $x_+=\max(x,0)$. The exponent $h$ measures how many nonzero frequencies survive the first completion. The modulus after $j$ differences has exponent $w_j$. Define
\begin{align*}
 B_0&=\min(\xi-w_0/2,w_0/2),\\
 B_j&=2^{-j}\min(\xi-\sigma,\xi-w_j/2,w_j/2)\quad(j=1,2),\\
 g&=\tfrac12\min\{\sigma,\max(B_0,B_1,B_2)\},\qquad
 \eta_*=\tfrac12\min\{\xi-\rho,\sigma,g-h\}.
\end{align*}

\begin{theorem}[One varying prime]\label{th:local}
Suppose $0<\sigma<\xi$, $0\le\rho<\xi$ and $z<1-\xi$. If $\eta_*>0$, then
\begin{equation}\label{eq:local}
             \frac rX|\mathcal T_r|\ll X^{-\eta_*+\oo}.
\end{equation}
The bound holds uniformly on compact sets within these inequalities, for arbitrary choices of the classes just specified. It also holds with the last factor replaced by either
\[
 \Gamma_s(mn)=I_s(mn)-\frac{\ind_{s\nmid mn}}{s-1},\qquad
 \Pi_s(m,n)=\ind_{s\nmid n}\big(I_s(mn)-1/s\big).
\]
If $rS^2\ll MX^{-\delta}$ for some fixed $\delta>0$, one can take $\eta_*=\min(\xi-\rho,\sigma)/2$ without any condition on $g$.
\end{theorem}

There are three different length requirements. We need many $n$ per class modulo $r$, many shifts of size $S$ in an interval of length $N$, and enough $m$ to complete a progression modulo $rs$. In particular no lower bound for the smallest prime of $r$ appears.

\subsection{Cutoffs and the first square}

It suffices to work on a common rectangle. For clarity, this reduction also applies to the maxima in Section~\ref{sec:intro}. Round $X^3\log m$ and $X^3\log n$ to the nearest integers. These integers and their sum decide all three interval tests exactly by placing each endpoint at a half-integer before taking $X^3\log$. Indeed the separation at the product scale is $\gg X^2$, and the rounding error is at most one. Clip the intervals to the relevant ranges first. Use a cyclic group of order $P\asymp X^3\log X$ large enough to avoid wrap-around. For $|j|\le P/2$ the normalized Fourier coefficient of any interval is $O((1+|j|)^{-1})$ by a geometric sum. At fixed frequencies the phases separate into factors on $m$ and $n$ independent of all primes. Absorb the three Fourier coefficients divided by their majorants into the joint weight. Summing the majorants costs $O((\log X)^3)$.

The three choices of last factor differ by $O(s^{-2}+s^{-1}\ind_{s\mid mn})$. At fixed $mn\asymp X$ their differences sum to $O(1/S)$, since such an integer has $O(1)$ prime factors in the block. The progression modulo $r$ contains $O(X/r)$ products, each with at most $\xo$ representations. Thus the relative cost is $X^{\oo}/S$. The sign of the correction can be seen directly from $\Pi_s=I_s-1/s+\ind_{s\mid n}/s$. Thus
\begin{equation}\label{eq:mainmask}
 I_r I_s-1/(rs)=I_r\Pi_s+(I_r-1/r)/s-I_r\ind_{s\mid n}/s.
\end{equation}

Use $\Pi_s$ and a nonnegative smooth majorant $f(m/M)$ of the $m$ interval with fixed compact support in $(0,\infty)$. Cauchy--Schwarz in $m$ bounds the square of the masked sum by $O(M\mathcal E)$, where
\begin{equation}\label{eq:first}
 \mathcal E=\sum_m f(m/M)
 \abs{\sum_{n,s}\beta_n b_s I_r(mn)\Pi_s(m,n)}^2,\qquad
 E_0=\frac{MN^2}{r^2}.
\end{equation}
We have $ME_0\asymp (X/r)^2$. Denote the two copies by $(n,s)$ and $(n',u)$.

For $n=n'$ use $|\Pi_s|\le I_s+1/s$. With $s\ne u$, the three congruences count $O(X/(rsu)+1)$ possible products. The one is absorbed since $rS^2\ll X^{1-\delta'}$ for some $\delta'>0$ by $z<1-\xi$ and $\sigma<\xi$. The terms with one or two constant factors cost the same. For $s=u$ count modulo $rs$. Summing and using the divisor bound gives $O(\xo X/r)$, or $\ll \xo r/N$ relative to $E_0$. This count works even when many $c_s$ are chosen to hit the same integer.

Otherwise
\[
        n'=n+r l,\qquad 0<|l|\ll N/r,\qquad (n,r)=1.
\]
If $s=u$, the product vanishes for $s\mid nn'$. On the remaining pairs, averaging the two centred indicators over $m$ modulo $s$ gives
$(s\ind_{s\mid l}-1)/s^2$. The progression modulo $r$ supplies a factor $1/r$. Poisson summation on the joint progression gives a negligible nonzero-frequency error because $M/(rS)$ exceeds a fixed power of $X$. There are $O(N/(rs))$ nonzero multiples of $s$ among the $l$'s, even when there are none. Thus the relative contribution is $\ll\sum_s s^{-2}\ll 1/S$.

\subsection{The surviving frequencies}

Let $s\ne u$, $D=rs$, and let $a_D$ be the class prescribed by $a,c_s$. Write $\e_d(x)=\exp(2\pi i x/d)$ and $\vf(t)=\int f(x)\exp(-2\pi i tx)\,dx$. Bars on residues denote modular inverses. The masks require $(n,D)=(n',u)=1$. On these pairs the $m$ sum is exactly
\begin{equation}\label{eq:poisson}
 \frac M{Du}\sum_{\substack{k\in\Z\\(k,su)=1}}
 \vf\left(\frac{kM}{Du}\right)
 \eph{D}{k a_D\inv{un}}\,
 \eph{u}{k c_u\inv{D n'}} .
\end{equation}
Indeed, modulo $s$ the transform of the single class minus $1/s$ is zero on the zero character and equals the class phase on the others. The same holds modulo $u$, whereas the factor modulo $r$ is a single class. Thus $k=0$ disappears but $(k,r)=1$ is not required.

Given a small fixed $\eps>0$, truncate to $0<|k|\le H=\lceil X^\eps rS^2/M\rceil$. Repeated integration by parts makes the tail smaller than any prescribed negative power of $X$, even after all summations. We have $H\ll X^{h+\eps}$ and $H<S$ for sufficiently small $\eps$. If $rS^2\ll MX^{-\delta}$, every nonzero frequency is negligible. This proves the last assertion of Theorem~\ref{th:local}.

For each fixed $s,l,k$, keep $s$ outside the next square. After removing $M/(rS^2)$, the remaining weights from \eqref{eq:poisson}, including the transform, are bounded, depend on $u$ and are independent of $n$. Cauchy--Schwarz in $n$ removes $\beta_n\overline{\beta_{n'}}$ and bounds the squared inner sum by
\begin{equation}\label{eq:second}
             \ll N\sum_{u,v}|T(u,v)|.
\end{equation}
Here $u,v\ne s$, and $T$ sums the cross product of the two phases, with masks, over the intersection of the intervals for $n$ and $n'$. The terms $u=v$ contribute $O(SN)$ to the sum of absolute values.

For $u\ne v$ the summand is $K_D(n)K_u(n)\overline{K_v(n)}$, with
\begin{align}\label{eq:k}
 K_D(n)&=\ind_{(n,D)=1}\eph{D}{A\bar n},\qquad A=k a_D(v-u)\inv{uv}\pmod D,\notag\\
 K_u(n)&=\ind_{u\nmid n'}\eph{u}{k c_u\inv D\,\inv{n'}}.
\end{align}
Use the same definition for $K_v$. A masked summand is always zero at a forbidden inverse. The argument of the last two inverses is $n+r l$.

\subsection{Removing periods without losing the masks}

Put $J=\lfloor N/(4S)\rfloor$ and $\Delta_b K(n)=K(n+b)\overline{K(n)}$. For $j=1,2$ take $d_1=u,d_2=v$ and let $K$ be the product in \eqref{eq:k} with the first $j$ periodic factors of periods $d_1,d_2$ deleted, retaining $K_D$. Then
\begin{equation}\label{eq:vdC}
 \left|\frac{T}{N}\right|^{2^j}\ll
 \frac1J+\frac1{J^j}\sum_{0<|i_1|,\ldots,|i_j|<J}
 \frac1N\left|\sum_{n\in I_{\boldsymbol i}}
 \Delta_{i_j d_j}\cdots\Delta_{i_1 d_1}K(n)\right|.
\end{equation}
For $j=0$ use the original sum, without $1/J$. To see the first step, write the sum as the average of its translates by $iu$, $1\le i\le J$, translating the interval indicator too. The common $K_u(n)$ comes outside that average. Apply Cauchy--Schwarz on the union of the supports, of size $O(N)$. The equal shifts cost $O(1/J)$ after normalization. Group different shifts by their difference, translating once more to leave an intersection of intervals. This proves the case $j=1$. Square the bound and apply Cauchy--Schwarz to the average before repeating with period $v$. The remaining $v$ factor after one difference is still periodic and bounded by one. This proves \eqref{eq:vdC}. Only the removed factors have lost their masks.

The surviving modulus $W$ is $Duv,Dv,D$ for $j=0,1,2$, respectively, so $W\asymp X^{w_j}$. For any additive twist modulo $W$ the complete sum of the remaining product is bounded by
\begin{equation}\label{eq:gcd}
       \xo\sqrt W\,\sqrt{(D,k)(D,u-v)}
                    \prod_{b=1}^j\sqrt{(W,i_b)} .
\end{equation}
Here is the local verification. At an odd prime $\pi\mid W$ with nonzero coefficient and nonzero shifts modulo $\pi$, a translate of the pole to zero leaves, in the two-difference case, the phase up to a nonzero scalar
\[
       (x+b+c)^{-1}-(x+b)^{-1}-(x+c)^{-1}+x^{-1}.
\]
The residue at zero is $1$ or $2$, including the cases $b=c$ and $b=-c$. With zero or one difference the initial pole also survives. Adding a linear phase does not remove it. In particular the second derivative has a nonzero pole of order three in odd characteristic. The prime case of \cite[Proposition 4.6]{Poly} gives $O(\sqrt\pi)$. Cancelling coincident rational terms can restore at most four masked points, each costing at most one.

At $\pi=2$ a constant suffices. At other exceptional primes use the trivial bound $\pi$. The places $u,v$ still present have unit coefficients since $0<|k|<S$. At $D$ the coefficient can vanish only at primes dividing $k(u-v)$. Each removed period is coprime to $W$. Multiplication by the Chinese remainder theorem proves \eqref{eq:gcd}, since $C^{\omega(W)}=\xo$ for every fixed $C$. Completing an interval of length $O(N)$ replaces $\sqrt W$ in that estimate by
\[
          O\big((\sqrt W+N/\sqrt W)\log(2W)\big).
\]
Indeed one first sums whole periods and then uses the Fourier series of the final interval.

\subsection{Averaging the common factors}

For any $d,B\ge1$ with $d$ integral,
\begin{equation}\label{eq:gcdavg}
 \sum_{1\le b\le B}\sqrt{(d,b)}
 \le\sum_{e\mid d}\sqrt e\,\lfloor B/e\rfloor\le B\tau(d).
\end{equation}
Average in \eqref{eq:vdC} first over the nonzero shifts for fixed $W$. Next, with $D$ fixed, each nonzero difference $u-v$ occurs $O(S)$ times. Finally average over $0<|k|\le H$. Formula \eqref{eq:gcdavg} at these three steps costs only $\xo$. We use denominators $J^j,S^2,H$ throughout, so the positive majorants can be summed over all integers in the boxes.

It follows that the sum of $|T/N|^{2^j}$ over $k,u,v$ with $u\ne v$, divided by $HS^2$, is
\[
       \ll \xo\left(\ind_{j>0}\frac SN+
                     \frac{X^{w_j/2}}N+X^{-w_j/2}\right).
\]
Take the $2^j$-th root by Hölder, restore $u=v$ at relative cost $O(1/S)$ and take the square root in \eqref{eq:second}, using Cauchy--Schwarz in $k$. The average absolute value over $k$ of the inner sum on $n,u$ is $\ll NSX^{-g+\oo}$ with the best $j$. The remaining factors in $\mathcal E$, from $s,l,k$ and Poisson summation in that order, are
$O(S(N/r)HM/(rS^2))$. Hence
\begin{equation}\label{eq:closing}
  \mathcal E/E_0\ll \xo\left(r/N+1/S+HX^{-g}\right).
\end{equation}
Taking the square root in \eqref{eq:first} and allowing $\eps$ to be arbitrarily small proves Theorem~\ref{th:local}.

\section{Returning to the three primes}\label{sec:two}

\subsection{The common estimate for fixed sequences}

We prove Theorem~\ref{th:fixed}. Use the cutoff reduction from Section~\ref{sec:local}. Split each prime range into dyadic intervals, with a possible final truncation, using zero weights outside the required sets. This costs a power of $\log X$. For the ordered pair $(q_1,q_2)$ let $r=q_1q_2$, retaining the assignment of the two sites. Take $s=q_3$, and combine the prescribed classes at the first two primes by the Chinese remainder theorem. In expressions such as $I_r=I_1I_2$ the subscript $r$ specifies the resulting progression.

With $j=2$ we have $\rho\le0.336$, $\sigma\le0.168$ and $w_2\le0.504$ up to $O(1/\log X)$ from endpoints. On \eqref{eq:range} the term $\xi-w_2/2$ is smaller than both $\xi-\sigma$ and $w_2/2$. Consequently $g\ge(\xi-0.252)/8$ and $h\le\xi-0.328$ up to the same endpoint errors. The local saving is at least $\eta(\xi)$. Summing $X/r$ over the pairs costs $O(X)$ by Mertens' theorem.

To see why two differences matter, take $\rho=0.336$, $\sigma=0.168$ and $\xi=253/750$. The successive $w_j$ are $0.840,0.672,0.504$. Direct completion gives $\xi-w_0/2<0$. One difference gives only $(\xi-0.336)/4<h$ at the stage of $g$. Two give $(\xi-0.252)/8>h=\xi-0.328$. The excess now equals $\xi-\rho$, giving the saving $1/1500$ after the last square root.

For $A$, use the identity
\begin{equation}\label{eq:telescope}
 I_{\q}-\frac1Q=I_r\left(I_s-\frac1s\right)
  +\frac{I_1}{s}\left(I_2-\frac1{q_2}\right)
  +\frac1{sq_2}\left(I_1-\frac1{q_1}\right).
\end{equation}
For each of the last two terms sum first over the primes occurring only in denominators, with the original joint weight. The new weight is bounded. With one or no prime fixed, the product of the fixed modulus and the square of the varying scale is $\ll X^{0.504}$, much smaller than $M$. The last assertion of Theorem~\ref{th:local} applies.

For $G$, retain $\Gamma_3$ and expand $\Gamma_1\Gamma_2$. The leading term is $I_r\Gamma_3$, already estimated. In the other three terms let $r'$ be the product of primes at which an incidence is retained, allowing $r'=1$. At an omitted prime the mask splits into one on $m$ and one on $n$. Fix the whole pair before applying the last assertion of Theorem~\ref{th:local} with $r'$. The coefficient is $O(r'/r)$, cancelling the change of scale from $X/r$ to $X/r'$. This proves \eqref{eq:fixed}. In fact this entire argument for $G$ allows both sequences to depend on the pair.

\subsection{A prime known to just one sequence}\label{sec:hybrid}

The last two terms in \eqref{eq:telescope} require more care when a sequence can read the summation prime. We give the estimate that replaces those two steps. The first term remains covered by the fixed-modulus theorem.

\begin{lemma}\label{lem:hybrid}
Let $r_0$ be a fixed prime or $1$, and $q\asymp D$ a varying prime coprime to $r_0$. For a $1$-bounded sequence $c_n$ on an interval of length at most $U$, independent of $q$ and with $U\ge r_0$, one has
\[
 \sum_{q\asymp D}\sum_{\chi_0\bmod r_0}
 \sum_{\substack{\chi_q\bmod q\\ \chi_q\ne\chi_{\rm pr}}}
 \abs{\sum_n c_n\chi_0(n)\chi_q(n)}^2
       \ll (U+r_0D^2)U .
\]
The prime $q$ is the only modulus that the coefficients $c_n$ must ignore.
\end{lemma}
\begin{proof}
Sum first over $\chi_0$. Orthogonality gives $\ph(r_0)$ times the sum over unit classes $a$ of the squared sums for $n=a+r_0j$. For each class the argument of $\chi_q$ becomes $j+a\overline{r_0}$ after removing a unit factor. Write $P(t)=\sum_j c_{a+r_0j}\exp(2\pi ijt)$. The Gauss expansion of a nonprincipal character modulo a prime has normalizing modulus $\sqrt q$. Thus the character sum over $j$ is, up to a unit factor,
\[
  q^{-1/2}\sum_{h=1}^{q-1}\overline{\chi_q(h)}
        \eph{q}{h a\overline{r_0}}P(h/q).
\]
Bessel's inequality bounds the sum of its squares over these characters by $\sum_{h=1}^{q-1}|P(h/q)|^2$. The translation depending on $q$ has disappeared.

The reduced fractions are separated by $\gg D^{-2}$ on the circle. Over disjoint intervals of this length about the fractions, bound each point value of $|P|^2$ by its interval average plus the variation. Shift the initial index to zero without changing $|P|$. The total variation is at most $2\|P\|_2\|P'\|_2$. Parseval gives the bound $O((D^2+U/r_0)\sum_j|c_{a+r_0j}|^2)$, with an absolute constant for bounded interval ratios. Sum over $a$ and multiply by $\ph(r_0)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:data}, upper bounds]
Only $A$ remains. For the residual term $(I_r-1/r)/s$, first sum the weights against $1/s$. Replace $1/r$ by $\ind_{(mn,r)=1}/\ph(r)$. At fixed pair the absolute cost is
$\ll (X/r)\sum_{\pi\mid r}1/\pi$ by counting multiples in the two intervals, both longer than $r$. Expand the resulting discrepancy in nonprincipal characters modulo $r$.

Partition them according to their exact set of nonprincipal components. Pick one such component $q$ and put $r_0=r/q$. Since the data sets are disjoint, at least one sequence ignores $q$. Denote its length by $U$, its character sum by $B(\chi)$, and the other length and sum by $V,C(\chi)$. At fixed pair,
$\sum_{\chi\bmod r}|C(\chi)|^2\ll V^2$ by orthogonality and $V\gg r$. As $\ph(r)\asymp r$, Cauchy--Schwarz bounds the contribution, divided by $X/r$, by
\[
             \ll U^{-1}\left(\sum_{\chi:\,\chi_q\ne\chi_{\rm pr}}
                         |B(\chi)|^2\right)^{1/2}.
\]
The condition on the other component can now be dropped. Summing this bound against $1/q$ on a dyadic block by Cauchy--Schwarz and Lemma~\ref{lem:hybrid} costs
\[
  \ll \left(\frac1D+\frac{r_0D}{U}\right)^{1/2}.
\]
Indeed $\sum_{q\asymp D}1/q^2\ll1/D$. Sum against $1/r_0$ and use $U\gg X^\xi$ and $r_0D\ll X^{0.336}$. The resulting exponent is at least $\eta(\xi)$. The obstruction was proved in Section~\ref{sec:intro}.
\end{proof}

\subsection{Saturating the diagonal}\label{sec:lower}

Use full rectangles and take three disjoint dyadic prime blocks immediately below $X^{0.168}$, one per site. For a fixed ordered pair $q_1,q_2$ and fixed $m$ coprime to $r$, let $H_m$ count the primes $s$ for which some $n$ gives both incidences $I_r(mn)I_s(mn)=1$. Set $H_m=0$ if $(m,r)>1$. Since $N=o(rs)$, there is at most one such $n$ per $s$. Also $H_m\ll N/r$, since each admissible $n$ contributes only $O(1)$ prime factors of $F_3(mn)$ from the block. Counting first $n$ coprime to $rs$ and then $m$ in the required class gives
\[
            \sum_m H_m\gg (X/r)/\log X
\]
by the prime number theorem, since $M/(rs)$ grows by a power.

Take $\beta_n=1$ and independent uniform signs $b_s$. For $A$ the coefficient of $b_s$ in the row sum $Z_m=\sum_s b_s\sum_n A_{\q}(mn)$ is $1-\#\{n\}/(rs)=1-o(1)$ at each success. Thus $\E Z_m^2\gg H_m$. The fourth moment is at most $3(\E Z_m^2)^2$. Interpolation gives
\[
 \E |Z_m|\gg \sqrt{H_m}\gg H_m\sqrt{r/N}.
\]
Choose signs attaining at least the mean of $\sum_m|Z_m|$, and choose $\alpha_{q_1,q_2,m}$ to give each row its absolute value. One can do this separately for every pair because the weights on the triples are arbitrary. As $\sum_{q_1,q_2}1/r\gg(\log X)^{-2}$ on the designated blocks, this gives
\begin{equation}\label{eq:lower}
                  \mathcal S_A\gg X^{1-(\xi-0.336)/2-\oo}.
\end{equation}

For $G$ repeat the construction with $I_r(I_s-1/s)$. The successful coefficient is $1-O(N/(rs))$. Changing the last centring costs $\ll X^{1-0.168+\oo}$ in total, by the local comparison above. The strict subproducts in the expansion for $G$ cost $\ll X^{1-0.084+\oo}$ on these blocks. Both errors are smaller than \eqref{eq:lower}. This proves the sharpness assertion in Theorem~\ref{th:data} since the diagonal term realizes the minimum in \eqref{eq:range} up to and including $253/750$.

\subsection{Other sizes and an extra congruence}\label{sec:sizes}

For three equal prime exponents of sum $z$, let $\xi$ approach $2z/3$ from above. Then $h$ tends to $2z-1$ for $z>1/2$, and the two-difference value of $g$ tends to $z/48$. Thus $1/2<z<48/95$ admits narrow boxes with a positive saving.

A different distribution of sizes allows direct completion. Take
\[
  X^{0.2165}<q_1,q_2\le X^{0.2167},\qquad
  X^{0.0865}<q_3\le X^{0.0866},\qquad \xi=0.435.
\]
The small prime $s=q_3$ varies and is hidden from both sequences. We have $0.5195<\log_X Q\le0.520$ and $M\asymp X^{0.565}$. With $j=0$ we find $h\le0.0416$, $g\ge0.04325$ and $\xi-\rho\ge0.0016$, giving $\eta_*\ge0.0008$.

For $G$ the strict subproducts have $r'S^2\ll X^{0.3899}$, so the short completion applies. For $A$ the quantity $q_1q_2^2$ in a direct descent through \eqref{eq:telescope} can have exponent $0.6501$, exceeding the exponent of $M$. We therefore treat the whole residual term $(I_r-1/r)/s$ by Section~\ref{sec:hybrid}. With $U\gg X^{0.435}$, the ratio $r_0D/U$ is $\ll X^{-0.0016}$ and $1/D\ll X^{-0.2165}$. This gives the same saving $0.0008$ for the disjoint data in Theorem~\ref{th:data}. A permutation moves the size ranges and the information restrictions together.

Here the size tests (13)--(15) of \cite[Theorem 1.3]{Li} all pass for small enough $\eps$. At the upper corner $(\xi,\rho,\sigma)=(0.435,0.4334,0.0866)$ the exponent in (14) is $0.7806$ and that in (15) is $0.818925$ for $\vartheta=7/32$. The theorem uses separated modulus weights, a fixed residue and a short sequence with rough support and the Siegel--Walfisz property. Our joint weights and dependence on the pair are essential distinctions in this comparison.

More generally, set $\sigma=z/6$, $\rho=5z/6$, $\xi=\rho+\delta$. At $\delta=0$ the direct-completion value of $g$ is $z/12$. The inequality $2z-1<z/12$ leaves room for small positive $\delta$ and narrow boxes about two equal exponents $5z/12$ and the last exponent $z/6$ whenever $1/2<z<12/23$. In these boxes the strict subproducts still have exponent near $5z/12+z/3<1-5z/6$, and the active-prime estimate saves a positive power. This range describes that choice of sizes and excludes $z=12/23$.

\begin{cor}[An extra progression]\label{cor:extra}
Return to the initial three prime ranges and $0.337\le\xi\le0.3375$. One may replace $F_i(x)$ by $F_i(q_0x)$, with $q_0=1$ or a fixed prime $>3$ of size $\xo$. For squarefree $d\le X^{0.0008}$ take sets of unit classes $\A_d$ with $|\A_d|\le C^{\omega(d)}$, $C$ fixed, and weights of modulus at most $C^{\omega(d)}$. With fixed sequences the sum
\[
 \sum_{d}\sum_{a\in\A_d}\sum_{\q} b_{d,a,\q}
 \sum_{(m,n)\in\D_{d,a,\q}}\alpha_m\beta_n
       \ind_{mn\equiv a\bmod d}\,V_{\q}(mn)
     \ll_C X^{1-0.0001+\oo}
\]
holds for $V=A,G$, in absolute value. In particular for $A$ the subtracted term retains the factor $\ind_{mn\equiv a\bmod d}$.
\end{cor}
\begin{proof}
Use $d q_1q_2$ as fixed modulus and retain $d$ in every term of the descent for fixed sequences. No prime of $d$ can occur among the three. Here $\rho\le0.3368$ and $w_2\le0.5048$. In this ordering the two periods removed are the two varying primes, so the final modulus includes $d$. We have $\xi-\rho\ge0.0002$ and
\[
     g-h\ge (\xi-0.2524)/8-(\xi-0.3272)\ge0.0003375
\]
up to endpoint errors. The strict subproducts have no surviving frequencies. Finally $\sum_{d\le X^{0.0008}} C^{2\omega(d)}/d\ll \xo$ by the Euler product. This proof includes the case of unit roots of the product of the three forms for $d$ supported on primes $>X^{1/\log\log X}$, and also permits smaller primes because of \eqref{eq:gcdavg}.
\end{proof}

\section{Selecting a cofactor by a divisor}\label{sec:app}

Write $x=pt$, $X<pt\le2X$, with $p$ prime. We want to predict $\lambda(t)=(-1)^{\Omega(t)}$ from information on the three neighbours $F_i(pt)$. Here $\Omega$ counts factors with multiplicity. Under uniform sampling of $x$ on a dyadic interval, the three neighbouring smooth parts, with sites and exact valuations retained, already give a sharp cutoff for predicting $\lambda(x)$. By \cite[Theorem 7.1]{Pouly}, the optimal advantage tends to zero precisely when $\log y=o(\log X)$. Here we impose three prime divisors, reveal their labels jointly and select by a divisor of $t$ itself. These operations change the sampling law.

Two related experiments help distinguish the information available. Under harmonic sampling, \cite[Part III, Proposition 24.1 and Theorem 25.1]{PouR} treats joint tests of a rough cofactor and a valuation table below a reconstruction threshold, and prediction with one message. For two consecutive integers, \cite[Theorems 1.1 and 1.2]{PouJ} contrasts separate weights and partial disclosure with full prime labels that recover the integer. In the present problem we predict one sign. Theorem~\ref{th:rough} will allow the entire rough cofactor in a reference sum uniformly in $p$. Appendix~\ref{sec:more} specifies which extra data our transfer permits in the selected population.

\subsection{The population and the two windows}

Write $L=\log X$, $\ell=\log L$. Choose any set of primes from one of the families
\[
  \R:\quad X^{0.498}<p\le X^{0.502},
       \qquad
  \PP:\quad 5\le p\le X^{\oo}.
\]
In the second case the largest allowed exponent tends to zero. Partition the chosen set into at most $L^{C_0}$ cells, and let $U(p)$ be the cell of $p$. Set
\[
  T=T_p=X/p,\quad\theta_p=\log_X T,\quad \nu=\sum_p 1/p,\qquad
  \av{f}=\frac1X\sum_p\sum_{T<t\le2T} f(p,t).
\]
For relative estimates assume $\nu\ge L^{-C_1}$, with $C_0,C_1$ fixed. The incidence law is uniform on the quintuples $(p,t,q_1,q_2,q_3)$ for which $I_{\q}(pt)=1$. Thus if a pair admits three triples it has weight three in this law.

For exponents $a<b$ put
\[
 J_{a,b}(t)=\ind_{\exists\, k\mid t:\ X^a<k\le X^b}.
\]
The fixed rule $J_0$ uses $a_0=0.3361$, $b_0=0.3388$. For the adaptive rule partition $(0.167,0.168]$ into $40$ left-open, right-closed bins of width $0.000025$. Sort the three upper endpoints of the bins of $\log_X q_i$ as $u\le v\le w$, keeping their sites and resolving ties by the site number. Write $z_+=u+v+w$ and $\lfloor x\rfloor_6=10^{-6}\lfloor10^6 x\rfloor$. Use
\begin{equation}\label{eq:window}
   a=u+v+10^{-5},\qquad
   b=\left\lfloor\frac{8-8.5z_+-8u}{7}\right\rfloor_6-7\cdot10^{-6}.
\end{equation}
This fixes $J_1=J_{a,b}$ before seeing $p,t$. Always $a\le0.336010$, $b\ge0.338850$, so $J_1\ge J_0$. For instance three upper endpoints equal to $0.1675$ lead to $(0.335010,0.341243]$.

Why these endpoints? For $\xi=\log_X k\le0.337$ choose the site with upper endpoint $w$ as the varying prime. This minimizes the size of the fixed modulus. The gap $\xi-\rho$ is at least $10^{-5}$ and $g-h\ge0.001625$ in the two-difference estimate. For $\xi>0.337$ use $u$ as the varying prime, reducing the number of frequencies. Now $\xi-\rho\ge0.001$ and
\[
           8(g-h)\ge8-8.5z_+-8u-7\xi\ge49\cdot10^{-6}.
\]
In both inequalities dyadic endpoints allow $O(1/L)$ errors. All three prime exponents stay in the original range. The active-prime bound in Section~\ref{sec:two} also uses the actual pair product, and the shorter subproducts still have no frequencies. Consequently the fixed-sequence proof gives a saving at least $3\cdot10^{-6}$ before the $\oo$ loss, throughout the window. Split the $k$ interval at $X^{0.337}$, and then into dyadic pieces, retaining the original sites in each piece.

\subsection{Statement of the application}

Fix $0<\alpha<1$, $y=\exp(L^\alpha)$ and an integer $1\le h_0\le L^{B_*}$. The observed table is
\begin{equation}\label{eq:table}
 \Ltbl(x)=\left((v_\pi(F_i(x)))_{\pi\le y,\,1\le i\le3},\,x\bmod h_0\right),
 \qquad \pi\ \text{prime}.
\end{equation}
Write $P_j$ for the incidence probability of $J_j=1$, $j=0,1$. For either selection write $\E_{\rm sel}$ for conditional expectation under the incidence law given that selection, and $\obs=(U(p),\q,\Ltbl(pt))$.

\begin{theorem}[Selected incidences]\label{th:app}
In the two families the following lower bounds hold, with each column referring to a single population.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & $\R$ & $\PP$\\\midrule
$\liminf P_0$ & $0.212483652$ & $0.166927900$\\
$\liminf P_1$ & $0.288942955$ & $0.227201308$\\
$\liminf(P_1-P_0)$ & $0.007847102$ & $0.005144665$\\
\bottomrule
\end{tabular}
\end{center}
For either rule,
\begin{equation}\label{eq:sign}
 \E_{\rm sel}\abs{\E_{\rm sel}\big(\lambda(t)\mid\obs\big)}
       \ll L^{\alpha-1} .
\end{equation}
The implied constant may depend on $\alpha,B_*,C_0,C_1$. In particular the optimal advantage over a fair guess for $\alpha=3/4$ is $O(L^{-1/4})$.
\end{theorem}

The outer expectation in \eqref{eq:sign} averages the absolute bias over the observed data. Individual observations can have much larger bias. The third line of the table has a separate proof. Subtracting two lower bounds from the first two lines would give no such conclusion. In fact deciding whether an integer has one divisor or many in the interval does not change its selection weight. For example $360$ has the four divisors $12,15,18,20$ in $(10,20]$. Their four contributions of $1/4$ will count that pair once per incident triple.

For the quartic product $\lambda(x)\prod_i\lambda(F_i(x))$ we have $\lambda(x)=-\lambda(t)$. The table determines the three small-prime contributions. The signs of the remaining parts of the three forms are absent from $\obs$, and the complement of the selection is also uncontrolled. In particular these percentages do not quantify cancellation of the full quartic correlation.

\section{Removing the three congruences after selection}\label{sec:transfer}

The law with density $1/Q$ will be our reference law. For $J=J_0$ or $J_1$, write $J_{\q}(t)$ for the selection, indicating its possible dependence on the triple.

\begin{prop}[Transfer]\label{prop:transfer}
For every $A_*>0$ and every complex test $f$ of modulus at most one,
\begin{equation}\label{eq:transfer}
 \abs{\av{\sum_{\q} J_{\q}(t)
      f(U(p),\q,\Ltbl(pt),\lambda(t))\,V_{\q}(pt)}}
           \ll_{A_*} L^{-A_*},\qquad V=A,G .
\end{equation}
The bound is absolute in the normalization $\av{\cdot}$ and uniform in $f$. It holds without a lower bound on $\nu$.
\end{prop}

The test may use the exact triple jointly with the full table. For $V=A$, \eqref{eq:transfer} compares the two unnormalized laws even with the sign present. We still have to prove cancellation for the reference law.

\subsection{One weight for all factorizations}

Fix an ordered box of three prime exponents. The endpoints $a,b$ are common to that box. Write $D(t)=\#\{k\mid t:X^a<k\le X^b\}$. Then
\begin{equation}\label{eq:multiplicity}
 J_{\q}(t)=\sum_{\substack{ku=t\\X^a<k\le X^b}}\frac1{D(t)}.
\end{equation}
The empty sum is zero. In particular $D(t)$ uses the whole interval before any split at $X^{0.337}$.

We need to form the weight in \eqref{eq:multiplicity} on the $u$ side using only a short description of $k$. Let $B=L^{1/4}$, $R=\exp B$. Outside a set of relative size $O_{A_*}(L^{-A_*})$ in each interval $(T,2T]$, we have $\Omega(t)\le B$ and no prime $\pi>R$ with $\pi^2\mid t$. For the first assertion use the polylogarithmic mean of $(3/2)^{\Omega(t)}$, obtained by a positive divisor expansion and an Euler product. For the second sum $O(1/\pi^2)$ over $\pi>R$ up to $\sqrt{2T}$.

Encode the prime factors of $k$ with multiplicities. Keep their exact values up to $R$ and for larger primes record a distinct type of entry containing $\lfloor R\log\pi\rfloor$. Give lists with more than $B$ entries weight zero. There are at most
$\exp(O(B^2+B\log L))=\xo$ lists. Given $u$, merge equal small primes. Treat each large entry as a separate prime, even if some codes agree. On the good set this is correct since the large primes anywhere in $ku$ are distinct. All divisor logarithms can be reconstructed to within $B/R$.

A wrong count now forces a divisor whose logarithm is within $R^{-1/2}$ of $aL$ or $bL$. The probability is at most the sum of $1/d+O(1/T)$ over the two resulting short bands of $d$, hence $\ll R^{-1/2}+X^{-0.15}$ since $b\le0.343516$ and $T\ge X^{0.498}$. Use the reciprocal of the reconstructed count, set to zero if the count is zero. The total reconstructed weight for a fixed $t$ is at most $\tau(t)$. Cauchy--Schwarz and the polylogarithmic second moment of $\tau$ absorb the exceptional sets to arbitrary logarithmic accuracy.

At $x\asymp X$,
\begin{equation}\label{eq:bounded}
       \sum_{\q}\big(I_{\q}(x)+1/Q+|G_{\q}(x)|\big)\ll 1.
\end{equation}
Indeed each form has boundedly many prime factors in the band, and the sums of reciprocal primes are bounded. Apply this bound before expanding the test. In particular the error above is paid once, without multiplication by the number of possible lists.

\subsection{A uniform expansion of the table}

For context on Kubilius models in total variation, see Ford \cite[Theorem 1]{FordShift} for shifted primes under a distribution hypothesis and Gorodetsky \cite{Gor} for sequences with positive level of distribution. The sieve comparison in \cite[Lemma 24.2]{PouR} already handles exact valuation cells with varying slopes and a fixed auxiliary modulus. Our signed sum requires an additional property. We need a single expansion in progressions whose pointwise error has a common $L^2$ majorant for all tests. We will also use this property on much shorter intervals in the sign argument. For a finite interval $V<v\le2V$, use the norm $\|g\|_{2,V}^2=V^{-1}\sum_{V<v\le2V}|g(v)|^2$.

\begin{lemma}\label{lem:table}
For $A_*>0$ there is $C_*=C_*(A_*,\alpha,B_*)$ with the following property. Take a real parameter $1\le K\le\ell$. Let $c$ be a positive integer, $cV\le 2X$, $\log V\ge C_*KL^\alpha$. Extend each test $\Psi$ bounded by one on the tables $\Ltbl(cv)$ by zero to formal tables outside its domain. It admits an expansion in values $\Psi(\mathcal T)$ at fixed partial tables times indicators of residue classes. The pointwise error is bounded by a nonnegative function independent of $\Psi$ with norm $\ll_{A_*}e^{-A_*K}$ in $\|\cdot\|_{2,V}$.
The indicators before substitution are conditions on $x=cv$, with moduli and total absolute coefficient mass at most
\begin{equation}\label{eq:complexity}
           \exp\big(O_{A_*}(K L^\alpha+\ell^4)\big)\le V^{1/10}.
\end{equation}
After substitution and reduction to progressions in $v$, the total absolute coefficient mass at any one modulus $h$ is $\ll L^{C}\tau(h)^C$ for a fixed $C$ independent of $K$. At fixed $K$ the list of terms before substitution is common to all eligible $c,V$.
\end{lemma}

\begin{proof}
Use the zero extension before capping or erasing any entries. For a test with additional arguments make the extension once on its full declared domain, using only those arguments and the table. Choose $B_1>\max(B_*+1,2A_*+2)$. Cap valuations at $1$ for $\pi>L^{B_1}$, and at $\lceil3B_1\ell/\log\pi\rceil$ below. For primitive linear congruences a power $\pi^a$ has probability $O(\pi^{-a}+1/V)$. For the forms evaluated at $cv$ one can divide out the gcd of the slope with the modulus if it divides the constant term. The latter is $1$ or $2$, so the bound changes by a bounded factor. Thus the probability of exceeding any cap is $O(L^{-B_1}+y/V)$. Twice the indicator of this event has norm $\ll L^{-A_*}$ and bounds the capping error for every test. We expand the capped test everywhere, including the exceptional integers.

Keep $2,3$, all primes dividing $h_0$, and the residue modulo $h_0$ separately. For any other prime at most one form vanishes, by the pairwise determinants. Divide the remaining primes into blocks
\[
            y^{2^{-j-1}}<\pi\le y^{2^{-j}},\qquad j\ge0.
\]
Stop when the upper endpoint drops below $2$. In each block let $N_j$ be the number of primes with a nonzero entry and set $k_j=\lceil C_2 K\rceil+j$. To expand the test, independently retain each nonzero prime entry in that block with probability $z$, setting all other entries in the block to zero. The expected test is a polynomial of $z$. Taylor expansion at zero through degree $k_j-1$, evaluated at one, involves only the mixed differences on sets of fewer than $k_j$ entries. Indeed the $k$-th derivative is $k!$ times a sum over $k$-sets of expected mixed differences, each bounded by $2^k$. Thus the remainder operator on bounded tables has norm at most
\[
                     R_j=2^{k_j}\binom{N_j}{k_j}.
\]
The block operators commute. Expanding the product of the exact operators minus their remainders bounds the total error by $\prod_j(1+R_j)-1$ pointwise.

In the model where residues at different primes are independent, the sum of the probabilities of nonzero entries in one block is bounded absolutely by Mertens' theorem, also when some primes divide $c$. For the second moment count pairs of $k$-sets according to the intersection size $i$. With absolute constants,
\[
  \E\binom{N_j}{k}^2\le
     \sum_{i=0}^k\frac{C_3^{2k-i}}{i!(k-i)!^2}
       \le \frac{C_4^k}{k!}.
\]
The last bound follows after multiplying by $k!$ and using $\binom{k}{i}/(k-i)!\le\binom{k}{i}$. Thus $\|R_j\|_2\le(4C_4)^{k_j/2}/\sqrt{k_j!}$. For sufficiently large $C_2=C_2(A_*)$ these majorants decrease by at least a factor two at each step and the first is $\ll e^{-A_*K}$, by $k!\ge(k/e)^k$. By independence and the triangle inequality the $L^2$ norm of the positive remainder bound is at most
\[
           \prod_j(1+\|R_j\|_2)-1\ll_{A_*} e^{-A_*K}.
\]

Here are the size details for passing to integers. A selected prime contributes its site and its capped positive valuation. Exact valuations are differences of two divisibility conditions, and at the cap there is only one. When the selected set is specified, the other ordinary entries of the partial table are set to zero without imposing any further congruences. In block $j$, the logarithm of both the number of choices and the modulus is $O(k_j(2^{-j}L^\alpha+\ell))$. This also bounds the logarithm of the sum of absolute coefficients, including all mixed differences. There are $O(\ell)$ blocks. The bounds $\sum_j k_j2^{-j}\ll_{A_*} K$ and $\sum_j k_j\ll_{A_*}\ell^2$ keep the leading cost proportional to $K$. The separate primes and $h_0$ cost $O_{B_1,B_*}(\ell^2)$ in the logarithm, since their number is $O(\ell)$ and their powers are polylogarithmic. The same estimates with larger constants apply to the square of the positive remainder bound. This proves \eqref{eq:complexity} after choosing $C_*$ large. For each consistent choice of classes the Chinese remainder theorem replaces its model probability by the empirical frequency with error $O(1/V)$. The entire second-moment error is $O(V^{-9/10})$, negligible even at $K=1$. The capping error also fits the claim since $K\le\ell$.

Finally fix the reduced modulus $h$ in the variable $v$. At an ordinary prime $\pi\nmid 6h_0$, a positive entry is impossible if $\pi\mid c$. Otherwise any selected power survives substitution in full. If $\pi^e\Vert h$, the divisibility condition at $\pi^e$ comes only from a valuation $e$ or $e-1$, with just the lower divisibility test at the cap. There are at most three sites and two choices of keeping or erasing the entry in the mixed difference. Each choice gives at most one class at this power. No unselected ordinary prime enters $h$. Thus the total multiplicity at ordinary primes is $\ll C^{\omega(h)}\le\tau(h)^{O(1)}$ for an absolute $C$.

At $\pi>3$ dividing $h_0$, first fix the residue of $x$ modulo $h_0$. With $f=v_\pi(h_0)$ the powers absorbed by this residue give $O(1+f)$ possibilities, including zero data. Higher powers have the bounded multiplicity just proved if $\pi\nmid c$, and positive entries are impossible if $\pi\mid c$. The product of these bounds is $\tau(h_0)^{O(1)}$. There are at most $h_0$ choices of residue. At $2,3$ all capped valuations, divisibility terms and classes together cost $L^{O(1)}$, since there are only two primes and their powers are polylogarithmic. A consistent class reduces under $x=cv$ to a single class after dividing by the common factor. This proves the claimed $L^{O(1)}\tau(h)^{O(1)}$ bound, summed over all residues at the given modulus.
\end{proof}

\subsection{Assembling the bilinear sum}

\begin{proof}[Proof of Proposition~\ref{prop:transfer}]
After the list approximation apply Lemma~\ref{lem:table} with $K=\ell$, $c=p,V=T$. This gives the common list and the error $O_{A_*}(L^{-A_*})$ in norm. Any other parameters of $f$ can be held fixed pointwise since its error majorant does not depend on them. The mass at fixed $t$ is at most $\tau(t)$ times the bound in \eqref{eq:bounded}. Use Cauchy--Schwarz with an arbitrarily large logarithmic saving in the lemma. The sum over $p$ costs at most $O(1+\ell)$ in this normalization.

Fix a cell, a box, a partial table, a list for $k$, and the two signs $\lambda(u),\lambda(k)$ giving the observed sign of $t=uk$. Put $m=pu$, $n=k$. A congruence on $x=mn$ is a sum of separated conditions obtained by fixing both residues modulo its modulus. This costs $\xo$ terms by \eqref{eq:complexity}. For fixed $m$, sum over $p\mid m$ in the given cell with the required conditions on $u=m/p$ and the reciprocal count computed from $u$ and the fixed list. This coefficient is bounded by $\tau(m)=\xo$ and is independent of the triple inside its box. The coefficient on $k$ checks the list, sign and residues. The value of $f$ gives the joint weight on $\q$.

On each dyadic piece the remaining restrictions include $X<mn\le2X$. The bilinear estimate proved for \eqref{eq:window} applies. All costs, including the number of lists, cells, tables and congruence terms, have product $\xo$. The uniform positive power saving absorbs them. The two approximation errors give \eqref{eq:transfer}.
\end{proof}

\section{The sign in the reference law}\label{sec:sign}

Write $\Pmin,\Pmax$ for the least and greatest prime factors, with $\Pmin(1)=\infty$ and $\Pmax(1)=1$. For $Z\ge2$ put $D_Z(t)=\prod_{\pi>Z}\pi^{v_\pi(t)}$ and $w_Z(t)=t/D_Z(t)$. In the reference law we can reveal even the exact integer $D_Z(t)$. We will use the case $Z=X$ for Theorem~\ref{th:app}.

\begin{theorem}\label{th:rough}
Fix $\delta>0$ and assume $a,b-a,\theta_p-b\ge\delta$, $p\ge5$, $T=X/p\ge X^{0.498}$. Uniformly for $y\le Z\le X$,
\begin{equation}\label{eq:rough}
 \sup_{|f|\le1}\abs{\frac1T\sum_{T<t\le2T}
    \lambda(t) f\big(D_Z(t),J_{a,b}(t),\Ltbl(pt)\big)}
       \ll_{\delta,\alpha,B_*} \frac{\log y}{\log Z}.
\end{equation}
The test may depend on $p$. The sum imposes no prime incidences. At $Z=X$ the bound is $O_{\delta,\alpha,B_*}(L^{\alpha-1})$.
\end{theorem}

Put $H=\log y=L^\alpha$ in this section. Two estimates drive the proof. We can decide the divisor condition from the large prime factors alone except when a rough quotient lies in a single boundary interval. To cancel the sign on the remaining small part, we adjust the accuracy of the table to the length of the sum. This produces a bound that can be summed over all dyadic lengths.

\subsection{Cancellation as a function of the length}

For $V\ge1/2$ write $\log^+V=\max(0,\log V)$ and $\Phi(V)=(1+\log^+ V/H)^{-2}$. For every positive integer $c$ with $cV\le 2X$ we have
\begin{equation}\label{eq:small}
 \sup_{|\Psi|\le1}\abs{\sum_{V<n\le2V}\lambda(n)\Psi(\Ltbl(cn))}
       \ll_{\alpha,B_*} V\Phi(V).
\end{equation}
The constants in the sign estimates can be ineffective. For $V\ge3$ and every fixed $D,E>0$,
\begin{equation}\label{eq:bv}
 \sum_{h\le V^{0.4}}\tau(h)^E
   \max_{a\bmod h}\abs{\sum_{\substack{V<n\le2V\\n\equiv a\bmod h}}\lambda(n)}
           \ll_{D,E} V(\log V)^{-D}.
\end{equation}
For unit classes at level $0.31$ see \cite[Lemma 7.1]{Pouly}. We detail the version above because reduction of the table can leave a nonunit class.

First take unit classes and no divisor weight. Apply Granville and Shao \cite[Theorem 1.1(b)]{GS} to the fixed multiplicative function $\lambda$. Its Dirichlet inverse is $\mu^2$. Both belong to their class $\mathcal C$, since the logarithmic derivative coefficients of the Euler factors $(1+p^{-s})^{\pm1}$ have modulus bounded by the von Mangoldt function. The restriction of $\lambda$ to primes is minus the indicator of primes, so the required distribution on the primes follows from Bombieri--Vinogradov. The Siegel--Walfisz condition follows from Davenport's bound for $\mu$ against linear phases \cite{Dav}, also stated in \cite[Example 3, (1.3)]{GT}. Indeed $\lambda=\mu*\ind_{\square}$, where $\ind_{\square}$ is the square indicator. In a sum up to $Y$, truncate the square root at $(\log Y)^B$, bounding the tail by $O(Y/(\log Y)^B)$. On the remaining sums the phase is still linear, so one obtains arbitrary logarithmic savings uniformly in the frequency. Additive orthogonality gives the corresponding bound in progressions and hence the Siegel--Walfisz condition. The theorem applies to all moduli up to $V^{0.4}$ at both endpoints for large $V$.

To remove the principal term, sum over $d\mid h$ by inclusion-exclusion and use complete multiplicativity. The remaining lengths are at least $V^{0.6}$, and $\sum_{h\le V}\tau(h)^C/\ph(h)\ll(\log V)^{O_C(1)}$ by the Euler product. For nonunit classes write $g=(a,h)$ and divide through by $g$. The modulus $h/g$ is at most $(V/g)^{0.4}$. Bound the maximum over $g$ by a sum and apply the unit-class estimate at $V/g$. The additional harmonic sum costs a logarithm. Finally insert the divisor weights by Cauchy--Schwarz using the trivial bound $O(V/h+1)$ for one factor and arbitrarily strong savings for the other. This gives \eqref{eq:bv}.

Apply Lemma~\ref{lem:table} with $A_*=12$ and its constant $C_*$. If $\log V<C_*H$, the trivial bound suffices in \eqref{eq:small}. Otherwise take
\[
              K=\min\{\ell,\log V/(C_*H)\}.
\]
The remainder costs $O(Ve^{-12K})$ by Cauchy--Schwarz. At any reduced modulus the sum of absolute coefficients is $\ll L^C\tau(h)^C$ uniformly in $K$, and all moduli are at most $V^{1/10}$. By \eqref{eq:bv} the progression terms cost $\ll V L^C(\log V)^{-D}\ll V L^{-12}$ for large fixed $D$, since $\log V\ge C_*L^\alpha$. This proves \eqref{eq:small}, as $e^{-12K}+L^{-12}\ll_{\alpha,B_*}\Phi(V)$. Taking $K=\ell$ and a larger $A_*$ also gives $O_{A_*}(VL^{-A_*})$ for $\log V\ge C_*(A_*)H\ell$.

\subsection{One cutoff for the divisor condition}\label{sec:cut}

Put $A=X^a$, $B=X^b$ and $J=J_{a,b}$. The following reduction is a version of the divisor-gap argument in \cite[Section 2]{Ten}. It applies on any dyadic interval with $T/A\ge Y$.

\begin{lemma}\label{lem:change}
Let $3\le Y\le B/A$, $A\ge1$ and $T/A\ge Y$. For $T<t\le2T$ define
\[
  D=D_Y(t),\qquad w=t/D,\qquad
  d=\max\{e:e\mid D,\ e\le B\},\qquad v=D/d .
\]
Then
\begin{equation}\label{eq:gap}
 J(t)=\ind_{dw>A}=\ind_{Av<t},\qquad
 J^*(D):=\ind_{Av\le T}\le J(t).
\end{equation}
Moreover $T^{-1}\sum_{T<t\le2T}(J(t)-J^*(D_Y(t)))\ll 1/\log Y$.
\end{lemma}
\begin{proof}
A witness for $J$ splits into a divisor of $D$ at most $d$ and a divisor of $w$ at most $w$. Conversely, if $d>A$ then $d$ itself works. If $d\le A<dw$, multiply $d$ successively by the prime factors of $w$ until the product first exceeds $A$. At that step it is at most $AY\le B$. Since $t=dvw$, this proves the identities, including the case $d=B$. The weak inequality defining $J^*$ uses the open lower endpoint $T$.

A disagreement requires $T/A<v<2T/A$, with $v\mid t$ and $\Pmin(v)>Y$. Each such $v$ has $O(A)$ multiples on the dyad. It remains to count the possible $v$.

For $R\ge Y\ge3$ the number of $Y$-rough integers (those with $\Pmin(n)>Y$) in $(R,2R]$ is $\ll R/\log Y$. Indeed $\log n=\sum_{d\mid n}\Lambda(d)$ and Chebyshev's bound give
\[
  \sum_{\substack{R<n\le2R\\\Pmin(n)>Y}}\log n
   \ll R\sum_{\substack{m\le2R\\\Pmin(m)>Y}}\frac1m
   \le R\prod_{Y<\pi\le2R}(1-1/\pi)^{-1}
   \ll R\frac{\log(2R)}{\log Y}.
\]
The count also holds for integers greater than one in a dyadic interval crossing $Y$, since such rough integers up to $2Y$ are prime. Taking $R=T/A$ gives $O(T/(A\log Y))$ candidates, as required.
\end{proof}

For example, let $(A,B]=(10,30]$, $Y=3$ and $T=300$. Both $310$ and $465$ have $D=155$, $d=5$ and $Av=310$. The divisor $10$ fails the strict lower endpoint for $310$, whereas $15$ works for $465$. The approximation $J^*$ returns zero for both. The missed hit comes from the boundary quotient $v=31$ in $(30,60)$.

\subsection{A summable bound for the small part}\label{sec:smooth}

Fix $y\le Y\le X$ and let $z=\log Y$. For $1/2\le W\le 2X$ put
\[
 M_Y(W)=\sup_{\substack{c\in\mathbb Z_{\ge1},\ cW\le2X\\|\Psi|\le1}}
   \frac1W\abs{\sum_{\substack{W<w\le2W\\\Pmax(w)\le Y}}
           \lambda(w)\Psi(\Ltbl(cw))}.
\]
Write $S_c(W)$ for the inner sum with $\Psi$ fixed. The supremum allows the new slope $cd$ when a divisor $d$ is removed. We claim that
\begin{equation}\label{eq:W}
          M_Y(W)\ll \Phi(W)+\frac H z
                  \left(1+\frac{\log^+ W}{z}\right)^{-2}.
\end{equation}
Both terms have sum $O(H)$ over dyadic scales of $W$. We first get the bound without the decay in the second term, then recover that decay by using the prime powers in the smooth part twice.

On prime powers one checks the identity
\begin{equation}\label{eq:inverse}
 \lambda(w)\ind_{\Pmax(w)\le Y}
   =\sum_{\substack{hn=w\\\Pmin(h)>Y}}\mu^2(h)\lambda(n).
\end{equation}
At each prime above $Y$ the two terms cancel. Apply \eqref{eq:small} at length $W/h$ and slope $ch$, whose product is $cW$. We obtain
\[
 M_Y(W)\ll\sum_{\substack{h\le2W\\\Pmin(h)>Y}}
                 \frac{\Phi(W/h)}h
        \ll \Phi(W)+H/z .
\]
Indeed $h=1$ gives the first term. For $h>1$ and $2^{j-1}\le W/h<2^j$, $j\ge0$, the reciprocal mass is $\ll1/z$ by the rough count in Lemma~\ref{lem:change}. The sum of $(1+j/H)^{-2}$ is $O(H)$. In particular $M_Y(W)\ll H/z$ for $W\ge Y$.

For $Z=X$ the choice $Y=X^\delta$ below gives $z=\delta L$. In that case the estimate just proved suffices, since $O(L)$ dyadic ranges each contribute weight $O(1/z)$ in the final summation. To handle smaller $Z$, we need decay as $\log W/z$ grows.

For $W\ge Y$ use $\log w=\sum_{d\mid w}\Lambda(d)$, where $\Lambda$ is the von Mangoldt function. Because $w$ is $Y$-smooth, we need only prime powers $d=\pi^j$ with $\pi\le Y$. We have
\[
 \sum_{\pi\le Y}\sum_{j\ge1}\frac{\log\pi}{\pi^j}\ll z,\qquad
 \sum_{\pi\le Y}\sum_{\pi^j>Y^2}\frac{\log\pi}{\pi^j}\ll 1/Y .
\]
The first estimate follows by partial summation, and the second by summing a geometric tail at each prime and applying Chebyshev's bound. Counting multiples of $d$ and using the first estimate bounds the number of smooth $w$ in the dyad by $O(Wz/\log W)$.

Replace $\log W$ by $\log w$ inside the signed sum, with error at most $\log 2$ per smooth integer. For $w=\pi^j n$, complete multiplicativity gives
\[
 S_c(W)\log W =
 \sum_{\substack{\pi\le Y,\ j\ge1\\\pi^j\le 2W}}
       \lambda(\pi^j)(\log\pi)\, S_{c\pi^j}(W/\pi^j)
       +O(Wz/\log W).
\]
Each inner sum uses the same table test and $c\pi^j(W/\pi^j)=cW$. Divide by $W$, bound the powers above $Y^2$ trivially and take the supremum. This gives
\begin{equation}\label{eq:logstep}
 M_Y(W)\log W\ll
     \frac{z}{\log W}+\frac1Y+
     \sum_{\substack{\pi\le Y,\ j\ge1\\ \pi^j\le\min(2W,Y^2)}}
     \frac{\log\pi}{\pi^j}M_Y(W/\pi^j).
\end{equation}
If $W\ge Y^3$, all lengths in the sum are at least $Y$. Inserting $M_Y(W/\pi^j)\ll H/z$ yields $M_Y(W)\ll H/\log W$. If $W\ge Y^5$, the lengths are at least $Y^3$ and their logarithms are at least $(3/5)\log W$. A second application of \eqref{eq:logstep} gives
\[
                  M_Y(W)\ll Hz/(\log W)^2 ,
\]
using $\log W\ll L\ll Y$. Together with the first bound below $Y^5$, this proves \eqref{eq:W}.

\subsection{Summing over the rough part}
\begin{proof}[Proof of Theorem~\ref{th:rough}]
Take $Y=\min(Z,X^\delta)$ and $z=\log Y$, so $H\le z$ for large $X$. Since $Y\le B/A$ and $T/A\ge X^{2\delta}$, replacing $J$ by $J^*$ costs $O(1/z)$ by Lemma~\ref{lem:change}. At fixed $D=D_Y(t)$ both $J^*(D)$ and $D_Z(t)$ are now known. Put $W=T/D$. The remaining sum over $w$ has absolute value at most $W M_Y(W)$, with $c=pD$ and $cW=X$.

For $D=1$, $W=T\ge Y$ gives normalized cost $O(H/z)$. For $D>1$ in a range $2^{j-1}\le T/D<2^j$, $j\ge0$, the rough count gives $O(T/(2^j z))$ choices. From \eqref{eq:W} their total contribution after division by $T$, summed over all $j$, is
\[
 \ll\frac1z\sum_{j\ge0}
       \left(\frac1{(1+j/H)^2}+\frac{H/z}{(1+j/z)^2}\right)
       \ll \frac H z.
\]
As $z\ge\delta\log Z$, this proves \eqref{eq:rough}.
\end{proof}

\section{Normalization and the gain from selection}\label{sec:mass}

A selected sum cannot give the denominator of its own selection probability. We first count all incidences with $t$ unrestricted. This is the one step in which no weight on $t$ is needed.

\begin{prop}[Full mass]\label{prop:mass}
For any $1$-bounded $b_{\q}$ independent of $p,t$ one has
\begin{equation}\label{eq:mass}
  \av{\sum_{\q} b_{\q} I_{\q}(pt)}
     =\nu\sum_{\q} b_{\q}/Q+O(X^{-0.008}).
\end{equation}
\end{prop}
\begin{proof}
For large $X$ each $p$ is coprime to every $Q$ in either family. For $\PP$ count $t$ in one class modulo $Q$ for fixed $p,\q$. The total normalized rounding error is $\ll X^{-0.496+\oo}$. For $\R$, $T$ may be smaller than $Q$.

In $\R$ replace the indicator of $(1,2]$ at $pt/X$ by a smooth weight $W$ with transitions of width $\Delta=X^{-0.01}$ and derivatives of order $j$ bounded by $O_j(\Delta^{-j})$. Take a fixed smooth transition profile, so $\|W'\|_1\ll1$. By \eqref{eq:bounded} and $\nu\ll1$, the change is $O(\Delta+X^{-0.498})$. If $a_Q$ is the class prescribed by the three forms, Poisson summation on $t$ gives the normalized sum
\[
  \sum_{\q,p}\frac{b_{\q}}{Qp}
     \sum_{k\in\Z}\widehat W\left(\frac{kX}{pQ}\right)
                    \eph Q{k a_Q\bar p}.
\]
The term $k=0$ gives the desired main term up to $O(\Delta)$. Since $pQ/X\le X^{0.006}$, repeated integration by parts restricts the rest to $0<|k|\le X^{0.02}$ with a negligible error.

Fix the ordered pair with product $r=q_1q_2$ and $k$. On dyadic blocks $p\asymp P$, $s=q_3\asymp S$ take out $1/(rPS)$ and apply Cauchy--Schwarz in $p$. Enlarge the resulting nonnegative square to all integers $n\asymp P$ coprime to $r$, retaining the mask $s\nmid n$ inside the sum. A cross term for $s,u$ has phase with denominator $rsu$ if $s\ne u$. At $r$ its inverse coefficient is $k a_r(u-s)\overline{su}$, and at $s,u$ it is a unit. The pairs with $s=u$ or $(u-s,r)>1$ number $O(S^2 X^{-0.167})$ by counting nonzero differences. Use the trivial bound for them.

For the other pairs the completed sum over $n$ is $\ll X^{0.336+\oo}$ by the zero-difference case of \eqref{eq:gcd} and interval completion, since $P\ll X^{0.502}<rsu$. Partial summation costs a bounded factor. Indeed $P/n$ and both transforms have bounded variation on the block since
$\sup_t|t\widehat W'(t)|\ll\int |(xW(x))'|\,dx\ll1$. With the factor $1/r$ set aside, the bound is
\[
       \ll \left(X^{-0.167}+X^{0.336+\oo}/P\right)^{1/2}
       \ll X^{-0.081+\oo}.
\]
Sum over $k$, the dyadic blocks and the pairs with weight $1/r$. The resulting error and the smoothing error are both within \eqref{eq:mass}.
\end{proof}

\subsection{The selected mass and the sign}

Put $B_X=\sum_{\q}1/Q$. By \eqref{eq:massq}, $B_X$ tends to a strictly positive constant. Use Proposition~\ref{prop:transfer} with $A_{\q}$, then Proposition~\ref{prop:mass}. For either selection $J$ and every fixed $D_*>0$ its incidence probability is
\begin{equation}\label{eq:ratio}
  \frac1{B_X}\sum_{\q}\frac1Q
       \frac1{\nu}\sum_p\frac1p
        \left(\frac1T\sum_{T<t\le2T}J_{\q}(t)\right)
           +O_{D_*}(L^{-D_*}).
\end{equation}
The assumption on $\nu$ permits division by the mass. Each probability is bounded away from zero without a numerical calculation. Indeed, count prime divisors $k$ in $(X^{a_0},X^{b_0}]$ on $(T,2T]$. Their mean number tends uniformly to $\log(b_0/a_0)>0$, by Mertens' theorem and $X^{b_0}/T=o(1)$. Their number per integer is bounded, and $J_1\ge J_0$.

For a test $|f(\obs)|\le1$, apply \eqref{eq:transfer} to $\lambda(t)f(\obs)$. In the reference sum fix $p,\q$ first. Theorem~\ref{th:rough} with $Z=X$ applies to the product of $J_{\q}(t)$ and the test, since $D_X(t)=1$ and the window margins are uniform. The absolute bound after summing the positive weights is $\ll \nu B_X L^{\alpha-1}$ up to an arbitrarily small logarithmic error. Divide by the selected mass and use the identity
\[
   \sup_{|f|\le1}\abs{\E_{\rm sel}\lambda(t)f(\obs)}
         =\E_{\rm sel}\abs{\E_{\rm sel}(\lambda(t)\mid\obs)} .
\]
This proves \eqref{eq:sign} with the average taken under the selected law. The optimal probability of a correct sign prediction equals one half plus one half of this last quantity, by choosing the more likely sign at each observation.

\subsection{A direct lower bound for the increase}\label{sec:increase}

The adaptive rule extends the fixed interval at both ends. We count a class of integers newly admitted at the upper end alone. This comparison uses the \emph{same} denominator in \eqref{eq:ratio} for the two rules.

For an ordered box with upper endpoint $b$ as in \eqref{eq:window}, take a prime
\[
                         X^{b_0}<k\le X^b,\qquad k\mid t .
\]
In $\R$, $t/k\le 2X^{0.502-b_0}<X^{a_0}$. Every divisor of $t$ either contains $k$ or is at most $t/k$. Thus $J_1-J_0=1$, and $k$ is unique since $2b_0>0.502$. The density of these $t$ in $(T,2T]$ is $\log(b/b_0)+o(1)$.

In $\PP$, also require a prime $l\mid t$ with
\[
                        X^b<l\le X^{1-b-\eps}
\]
for a small fixed $\eps>0$. Now $t/(kl)\le2X^{1-2b_0}<X^{a_0}$, so again the integer is newly admitted. The representation by $k,l$ is unique since $3b_0>1$ and their ranges are disjoint. The total rounding error from counting multiples of $kl$ after division by $T$ is $O(X^{1-\eps}/T)=o(1)$ uniformly in $p$. Use Mertens' theorem and then let $\eps$ decrease to zero.

For $i=1,\ldots,40$ put $u_i=0.167+0.000025i$, $u_0=0.167$ and
\[
       \omega_i=\log(u_i/u_{i-1}),\quad
       \Omega_*=\sum_i\omega_i,\quad
       \mathcal M(f)=\Omega_*^{-3}
       \sum_{i,j,k=1}^{40}\omega_i\omega_j\omega_k f(b_{ijk}),
\]
where $b_{ijk}$ is determined by the sorted endpoints. The bin masses follow from \eqref{eq:ratio} by Mertens' theorem, since repeated primes cost $o(1)$. We have shown
\begin{align}
  \liminf_{X\to\infty,\ \R}(P_1-P_0)&\ge
          \mathcal M\big(\log(b/b_0)\big),\label{eq:gainR}\\
  \liminf_{X\to\infty,\ \PP}(P_1-P_0)&\ge
          \mathcal M\big(\log(b/b_0)\log((1-b)/b)\big).\label{eq:gainP}
\end{align}
These right-hand sides are strictly positive. Appendix~\ref{sec:finite} gives rational lower bounds for the two finite sums. The argument does not assign the whole difference of two separate coverage estimates to the gain.

\subsection{The limiting divisor problem}\label{sec:couple}

Let $U_i$ be independent uniform variables on $[0,1]$, $R_0=1$ and $R_j=\prod_{i\le j}(1-U_i)$. Write $\mathcal K$ for the compact set of all subsums of the pieces $U_jR_{j-1}$. Their decreasing rearrangement has the Poisson--Dirichlet law of parameter one. Put
\[
      P_{a,b}(\theta)=\Prob\{\theta\mathcal K\cap(a,b]\ne\varnothing\}.
\]
At a fixed interior point the choice of open or closed endpoint does not matter. Indeed $\mathcal K$ is almost surely null, since $2^j$ intervals of length $R_j$ cover it and $j^{-1}\log R_j\to-1$. Given the independent normalized tail compact, membership of a fixed $0<x<1$ requires that the tail contain $x/(1-U_1)$ or $(x-U_1)/(1-U_1)$. Both variables have densities.

Tenenbaum \cite[pp. 207--208]{TenA} stated the existence and continuity of the density for a divisor between two powers of the integer. For powers $u<v$ the parameters there are $u/v$ and $1/v$. His proof in \cite[Theorem B and Section 2, especially (4) and Lemma 1]{Ten} reduces divisor gaps to large prime factors and finite integrals. Ford \cite[Theorem 1]{Ford} determines the order of magnitude of the counting function over a much wider range. In the notation of Haddad \cite[(20)]{Had},
\[
                     P_{a,b}(\theta)=h(a/\theta,b/\theta).
\]
Theorem 2 and Main Lemma 4 of \cite{Had} give a finite criterion using the $\lfloor\theta/(b-a)\rfloor$ largest pieces. For the fixed window at $\theta=1$ this number is $370$.

We give a quantitative dyadic version for windows of fixed positive width in the exponent. The proof uses the cutoff of Section~\ref{sec:cut} to control the error before identifying the limit. The resulting finite integral is useful for uniformity. Appendix~\ref{sec:finite} uses a different calculation for the numerical lower bounds.

\begin{prop}\label{prop:couple}
If $X^{0.498}\le T\le X$, $\theta=\log_X T$ and $a,b-a,\theta-b\ge\delta>0$, then
\begin{equation}\label{eq:couple}
          \frac1T\sum_{T<t\le2T}J_{a,b}(t)
          =P_{a,b}(\theta)+O_\delta(1/L).
\end{equation}
The probability is locally Lipschitz in $a,b,\theta$ under these margins.
\end{prop}
\begin{proof}
Set $Y=X^\delta$. Lemma~\ref{lem:change} allows $J^*(D_Y(t))$ in place of $J_{a,b}(t)$ with error $O_\delta(1/L)$. Integers divisible by $\pi^2$ for some prime $\pi>Y$ have normalized count $O(\sum_{\pi>Y}\pi^{-2})=O(1/Y)$. Apart from these integers, $D_Y(t)$ is squarefree.

Let $S(t)$ list $\log_X\pi$ for the distinct primes $\pi>Y$ dividing $t$. Its length is at most $k_0=\lceil 2/\delta\rceil$. For any finite indexed list $S$ write $s(U)$ for the sum on a subset of its indices. Define
\[
 F(S)=\ind_{\exists\,U\subseteq S:\ s(U)\le b,\ s(S\setminus U)\le\theta-a}.
\]
Here and below subsets are taken by index. For squarefree $D_Y(t)$ this is precisely $J^*$, because the largest admissible product minimizes its complementary product. We use $F(S(t))$ also on the exceptional integers, paying only their proportion.

Apply inversion on subsets, writing
\[
 c(S)=\sum_{U\subseteq S}(-1)^{|S|-|U|}F(U),\qquad
 F(S)=\sum_{U\subseteq S}c(U).
\]
We have $|c(S)|\le 2^{k_0}$ for lists under consideration. Upon summing over $t$, each squarefree product $m\le2T$ of primes above $Y$, including $m=1$, receives the weight
\[
  \frac{\lfloor2T/m\rfloor-\lfloor T/m\rfloor}{T}
     =\frac1m+O(1/T)
\]
times the coefficient of its list. There are $O_\delta(T/L)$ such $m$ by summing the rough count over dyadic intervals. Both rounding and deletion of $T<m\le2T$ therefore cost $O_\delta(1/L)$.

For each length $k$, order the primes and divide by $k!$. We may then allow repetitions, using indexed lists throughout. This costs $O_\delta(1/Y)$ by summing $1/\pi^2$ over a repeated prime and bounding each other reciprocal sum by $O_\delta(1)$. The product restriction $m\le T$ becomes $\sum_i u_i\le\theta$, where $u_i=\log_X\pi_i$. By Mertens' theorem,
\[
 \sum_{X^s<\pi\le X^t}\frac1\pi
        =\log(t/s)+O_\delta(1/L),\qquad \delta\le s\le t\le1.
\]
At fixed other coordinates, the subset inequalities and the product restriction divide a coordinate axis into $O_\delta(1)$ intervals and points. Individual prime atoms cost at most $1/Y$. Replacing one reciprocal prime measure at a time by $du/u$ therefore costs $O_\delta(1/L)$ in total, since all other measures have bounded mass in terms of $\delta$. The average on the left of \eqref{eq:couple} is thus
\begin{equation}\label{eq:integrals}
 \sum_{k=0}^{k_0}\frac1{k!}
 \int_{\substack{\delta<u_i\le1\\\sum_i u_i\le\theta}}
 c(u_1,\ldots,u_k)\prod_{i=1}^k\frac{du_i}{u_i}
       + O_\delta(1/L).
\end{equation}
The empty term is one. The integral sum is locally Lipschitz. Indeed, when the parameters move by at most $\eps$, a change requires a nonempty subsum to enter a band of width $O(\eps)$ about one of the thresholds. Fix all but one of its coordinates and use the bounded density on $[\delta,1]$. Empty sums cannot cause a change under the margins.

It remains to identify the integral sum at each fixed triple $(a,b,\theta)$. For an integer uniform up to $H=T$ or $2T$, the coupling of Haddad and Koukoulopoulos \cite[Theorem 1]{HK} gives expected $\ell^1$ distance $O(1)$ between the ordered logarithms of its prime factors, with multiplicity and zero padding, and the ranked pieces times $\log H$. After division by $L$, the subsum sets converge in probability in Hausdorff distance to $\theta\mathcal K$ in this coupling. Indeed, matching the same indices costs at most the $\ell^1$ distance, and $\log_X H=\theta+O(1/L)$. Neither endpoint belongs to the limiting set with positive probability. Hence each hit probability tends to $P_{a,b}(\theta)$. Subtracting the counts up to $2T$ and $T$ gives the same dyadic limit. This identifies the sum in \eqref{eq:integrals} pointwise for every admissible triple. The uniform error was obtained before taking this limit.
\end{proof}

Combining \eqref{eq:ratio} and \eqref{eq:couple} reduces the first two bounds of Theorem~\ref{th:app} to lower estimates for $P_{a,b}$. In $\R$ we take the minimum over $\theta\in[0.498,0.502]$ for each box. In $\PP$ use $\theta=1$ by uniform convergence and continuity. This order of operations permits arbitrary sets of allowed $p$ in each family.

\appendix

\section{Lower bounds by integer arithmetic}\label{sec:finite}

We give the finite inequalities behind Theorem~\ref{th:app}. The lower bounds for the increase require only $40^3$ terms. The lower bounds for the coverage itself use a larger recurrence. Neither calculation uses sampling.

\subsection{The gain}

For $x>y>0$ put
\[
 t=(x-y)/(x+y),\qquad
 L_3(x,y)=2(t+t^3/3+t^5/5).
\]
The positive series for $\log(x/y)$ gives
$L_3(x,y)\le\log(x/y)\le(x-y)/y$. In the numerators of \eqref{eq:gainR} and \eqref{eq:gainP}, use $L_3$ for the three bin weights and for each logarithm in the function of $b$. Round down each bin weight and the value of the function (after multiplication in the second case) to multiples of $10^{-14}$. In the denominator round up each bin weight using $(u_i-u_{i-1})/u_{i-1}$ at the same precision before summing and cubing. Multiplying the ratios by $10^9$ and rounding down gives $7\,847\,102$ and $5\,144\,665$, respectively. All endpoints are rational, so these instructions specify an integer computation.

\subsection{Two chances with successive pieces}

At total mass $u+v+d$, seek a subsum in $[u,u+d]$, or equivalently by complementation in $[v,v+d]$. Sort the distances so that $u\le v$. Initially they are $a,\theta-b$, and $d=b-a$. The first piece $w$ is uniform on the total mass. After it is removed, the rescaled remaining pieces have the starting law.

A hit in either target succeeds. If $u+d<w<v$, omit $w$ and continue at $(u,v-w)$. If $w<u$, provisionally take it and continue at $(x,v)$ with $x=u-w$. In this case observe the next piece $z$. In the branch $x+d<z<v$ the continuation would omit $z$. We can also succeed there if $z\in[u,u+d]$ or $z\in[v-w,v-w+d]$, since $z$ alone or $w+z$ then reaches an original target. For example, with $(u,v,d)=(4,10,1)$, the first piece $2$ leads to $(2,10)$. A second piece $4.5$ would be omitted at $(2,10)$, but already succeeds on its own at $(4,10)$. We make this extra check only in the omission branch, leaving the other continuation available for the same improvement at the next step.

\subsection{A recurrence with a specified rounding direction}

Measure lengths in units of $d/M$ so that the width becomes $M$. The integer $M$ in this appendix is a mesh parameter, unrelated to the length of an interval in the bilinear estimate. Put
\[
 i=\lfloor u\rfloor,\quad j=\lfloor v\rfloor,\quad
 H=i+j+M+2,\quad c=(j-i-1-M)_+,\quad D=10^9.
\]
Use symmetric entries $G_{ij}=G_{ji}$, unrelated to the kernel $G_{\q}$. For $j-i\ge M$ and $0\le k<i-M$ put
\[
 \mathcal Y_k=\{i-k-M+1,\ldots,i-k-2\}\ \cup\
 \begin{cases}
  \{j-i-M+1,\ldots,j-i-2\},&|k-(2i-j)|\ge M,\\
  \varnothing,&\text{otherwise}.
 \end{cases}
\]
In all remaining cases $\mathcal Y_k=\varnothing$. Use nonnegative indices only. In order of increasing $j$, then increasing $0\le i\le j$, compute
\begin{align}
  B_{ij}&=\left\lfloor\frac{\sum_{k<i}\sum_{l\in\mathcal Y_k}
                                   (D-G_{kl})}{H}\right\rfloor,\notag\\
 G_{ij}&=\left\lfloor
 \frac{D(M+\min(M,(j-i-1)_+))+\sum_{k<i}G_{kj}+
                            \sum_{l<c}G_{il}+B_{ij}}{H}
                       \right\rfloor .\label{eq:grid}
\end{align}

\begin{lemma}\label{lem:grid}
For all distances in the indicated cell, $G_{ij}/D$ is a lower bound for the probability of hitting a target.
\end{lemma}
\begin{proof}
The direct hit length is $M+\min(M,v-u)$. The two basic continuations integrate over $0<x<u$ at $(x,v)$ and $0<y<(v-u-M)_+$ at $(u,y)$. Keep only full cells and use the lower bounds already computed. The denominator, the total mass, is bounded above by $H$. This gives the direct term and the two sums in \eqref{eq:grid}.

To account for $B_{ij}$ fix $x\in[k,k+1)$ and put $y=v-z\in[l,l+1)$ for $l\in\mathcal Y_k$. In the first group of indices,
$u-x-M\le y\le u-x$, giving $w+z\in[v,v+M]$. In the second group,
$v-u-M\le y\le v-u$, giving $z\in[u,u+M]$. These inclusions follow by inserting the extreme endpoints of the four unit cells. The groups are disjoint by the imposed separation. In both groups $l<j-k-1-M$, hence the cells already occur in the second continuation at the child $(k,j)$ and lie in $0\le y<v-x-M$ up to null endpoints.

For those cells substitute $D$ for $G_{kl}$ in the child's numerator. Its own improvement lies in its first continuation and is untouched. Its upper denominator $k+j+M+2$ is at most $H$. Thus for this $x$ we can add at least $\sum_{l\in\mathcal Y_k}(D-G_{kl})/H$ to the rounded child lower bound in units of $1/D$. This replaces lower bounds inside a numerator. It does not require the unknown success probability to be at most $G_{kl}/D$. Integrating over the full $x$ cell and rounding down proves the correction. All child cells precede the parent after sorting. Induction therefore gives the stated bound.
\end{proof}

\subsection{Evaluating the cells}

Take $M=72$. In $\R$ the larger index is $\lfloor Ma/(b-a)\rfloor$. Minimize over all integer indices from $\lfloor M(0.498-b)/(b-a)\rfloor$ through $\lfloor M(0.502-b)/(b-a)\rfloor$ inclusive for the smaller one. In $\PP$ use the two distances $a,1-b$. The fixed rule gives the first row below. For the adaptive rule average the lower bounds over the ordered bins, using $(u_i-u_{i-1})/u_i$ rounded down at $10^{-14}$ in the numerator and the upper bounds of the first subsection in the denominator. This time use the smaller elementary lower bound for the bin weights to keep the arithmetic simple. All entries in the table are in units of $10^{-9}$.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Window & $\R$ & $\PP$\\ \midrule
$(0.3361,0.3388]$ & $212\,483\,652$ & $166\,927\,900$\\
$(0.33601,0.33885]$ & $216\,209\,502$ & $169\,868\,721$\\
Rule \eqref{eq:window} & $288\,942\,955$ & $227\,201\,308$\\
\bottomrule
\end{tabular}
\end{center}
The intermediate line displays one common enlargement. For the last line there are $11\,424$ distinct windows. Sorting the bins reduces the $40^3$ ordered cases to triples with multiplicity $1$, $3$ or $6$. The fixed interval is contained in every window, so it maximizes both $a/(b-a)$ and $(1-b)/(b-a)$. In $\R$ the larger index is the one for $a$, and in $\PP$ it is the one for $1-b$. Thus the largest sorted indices queried are
\[
 \left\lfloor\frac{72\cdot0.3361}{0.0027}\right\rfloor=8962,\qquad
 \left\lfloor\frac{72\cdot0.6612}{0.0027}\right\rfloor=17632.
\]
We evaluated a padded grid with bounds $i\le8965$, $j\le17765$. Its portion with $0\le i\le j$ contains $119\,099\,861$ cells. One evaluation stores sums of deficits $D-G_{ij}$ on the triangle and another stores rectangular sums of $G_{ij}$ with the reflected entries. Their integer values agree cell by cell. In both calculations even a full square of side $30002$ filled with $D$ has sum less than $10^{18}$. The final weighted sums use arbitrary-precision integers.

The numerical bounds follow from the lemma and \eqref{eq:ratio} and \eqref{eq:couple}, completing the proof of Theorem~\ref{th:app}. The positivity and the sign estimate in Section~\ref{sec:mass} are independent of this mesh.

\section{How much extra information can be retained?}\label{sec:more}

The reference estimate in Theorem~\ref{th:rough} admits the full integer $D_Z(t)$. In the incidence law a more limited statement suffices to give an example where the order of that estimate is attained. We give both the information constraint and the example, since they delimit the prediction problem.

\begin{prop}\label{prop:message}
Fix $y\le Z\le X$ before the observations, as in Theorem~\ref{th:rough}. One may append the following data to $\obs$.
\begin{enumerate}
\item The image of $D_Z(t)$ under a homomorphism from the multiplicative monoid of positive integers to a finite commutative monoid of size $\xo$.
\item A function of $p$ with at most $\xo$ possible values.
\item The indicator of $pD_Z(t)\ge C_X$.
\end{enumerate}
The maps and threshold may depend on the cell, the table and the box of three prime exponents, with uniform size bounds. Inside a box they are common to all exact triples. Write $\obs'$ for the enlarged observation. For either selection,
\begin{equation}\label{eq:message}
 \E_{\rm sel}\abs{\E_{\rm sel}(\lambda(t)\mid\obs')}
          \ll \frac{\log y}{\log Z}.
\end{equation}
For each fixed $\alpha<\gamma<1$ and $\log Z=L^\gamma$, there are such maps for which the left-hand side is $\gg L^{\alpha-\gamma}$.
\end{prop}

\begin{proof}
To extend Proposition~\ref{prop:transfer}, evaluate the maps at each fixed partial table of Lemma~\ref{lem:table}. On a formal table outside the domain use the zero composite test, assigning constant maps there if necessary. At fixed auxiliary data the composite test is bounded, so the same pointwise error works. In \eqref{eq:multiplicity}, $D_Z(uk)=D_Z(u)D_Z(k)$ even if $u,k$ have common factors. Fix the two images and the value transmitted by $p$. Separate the threshold on $(pD_Z(u))D_Z(k)$ by the interval expansion of Section~\ref{sec:local}. Its two phases can be put on the two sides before summing over $p\mid m$. The sum of the coefficient majorants is $\xo$. Hence \eqref{eq:transfer} holds with the extra data. In the reference law, at fixed $p,\q$ all these data are functions of $D_Z(t)$ and the table. The proof of \eqref{eq:sign} with Theorem~\ref{th:rough} proves \eqref{eq:message}.

For the converse, if some prime $s\in(y^{1/2},y]$ divides $pt+1$, let the table choose the largest one. Reveal $\lambda(D_Z)$ and $D_Z\bmod s$ jointly, and also $p\bmod s$ and the bit
\[
                        pD_Z\ge 2X/y^{1/3}.
\]
Use a neutral symbol when no $s$ exists. On a positive bit with $s$ present, $w=t/D_Z$ satisfies
\[
               w\le y^{1/3}<s,\qquad
               w\equiv-\overline{pD_Z}\pmod s .
\]
Thus $w$ and then $\lambda(t)$ are known. Use the resulting sign as test, and zero otherwise.

It remains to lower-bound this event in the reference law. At fixed $p,\q$ take $w\le y^{1/4}$, a prime $k$ in the selected window and $t=wkv$ with $\Pmin(v)>Z$. Then $D_Z=kv$, selection holds, and $pD_Z>X/y^{1/4}\ge2X/y^{1/3}$ for large $X$. Set $V=T/(wk)\ge X^{\delta/2}$, using any fixed common window margin $\delta$ as in Theorem~\ref{th:rough}. For $s\ne p$ in the indicated band the number of such rough $v\in(V,2V]$ with $s\mid pwkv+1$ is $\asymp V/(s\log Z)$. For two distinct such primes the upper bound holds with their product as modulus.

Indeed, the prescribed class is a unit. Sieve by the primes up to $Z$ outside the modulus. The two Bonferroni truncations at neighbouring orders near $C\ell$ cost $\xo$ integer errors since $Z^{C\ell+O(1)}=\xo$. For large fixed $C$, the tail in the main term is bounded relatively to $V$ divided by the modulus by
\[
                \sum_{j\ge C\ell-1}\frac{(\sum_{\pi\le Z}1/\pi)^j}{j!}
                 \ll L^{-10}.
\]
Mertens' theorem gives the counts. As $\sum_{y^{1/2}<s\le y,\,s\ne p}1/s\to\log 2$, the first and second moments of the number of hits, summed over these rough $v$, are respectively $\gg V/\log Z$ and $\ll V/\log Z$. Cauchy--Schwarz gives $\gg V/\log Z$ values with a hit. Sum over $k,w$. The reciprocal prime sum over $k$ is bounded below, and $\sum_w1/w\gg\log y$. There is a unique $w$ and a bounded number of choices of $k$ for any resulting integer. The count is therefore $\gg T\log y/\log Z$. The positive reference weights give a total $\gg\nu B_X\log y/\log Z$ in the normalization of \eqref{eq:transfer}. Applying that estimate to the test just constructed and dividing by the selected mass $\asymp\nu B_X$ proves the lower bound.
\end{proof}

For these maps and $\alpha<\gamma<1$, the mean absolute bias is therefore $\asymp L^{\alpha-\gamma}$. The maps reveal information beyond $\obs$. The optimal rate for Theorem~\ref{th:app} remains open.

\section*{AI assistance and verification}
\addcontentsline{toc}{section}{AI assistance and verification}
OpenAI's ChatGPT was used extensively for mathematical exploration, the proposed arguments and their re-examination, literature comparisons, writing, programming and document preparation. The accompanying programs check finite identities, endpoint cases, parameter inequalities and the integer recurrence. These computations do not verify the analytic proofs. No formal proof or independent human verification is claimed.

\newcommand{\journal}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/pdf/#1}{Hexagon \nolinkurl{#1}}}

\end{document}